\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newcommand{\torg}{\operatorname{Tor}}
\newcommand{\bex}{\operatorname{exc}}
\newcommand{\cokerT}{\operatorname{coker}}
\title{\bfseries\color{ink}A Continuum of Torsion Growth Rates on One Closed Five-Manifold}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={A Continuum of Torsion Growth Rates on One Closed Five-Manifold},pdfsubject={Torsion growth, modular Betti numbers and residual chains}}
\begin{document}
\maketitle
\begin{abstract}
Fix a prime $p$ and a bounded interval $[0,L]$. We construct one closed connected orientable smooth five-manifold for which every point of the interval is a limit of the base-$p$ logarithm of the order of the torsion in second integral homology divided by the covering degree. Only the tower varies. The covers are regular of degrees $p^j$, the defining subgroups have trivial intersection, and the torsion in this degree is elementary abelian at every level. The same limit measures the excess of the normalized second mod-$p$ Betti number over its rational counterpart. In dimension eight we prescribe the normalized third mod-$p$ Betti number while the rational third Betti number vanishes throughout.

Starting from Claude's two congruence chains, we realize countably many independent nullity limits on one finitely presented group. The construction separates pairs of free factors, uses nilpotent lamp operators to select equations, and removes a rational contribution by adjoining free generators. For each $0<\varepsilon<1$ a single group-algebra element with no nonzero left or right annihilator realizes every normalized nullity limit in $[0,1-\varepsilon]$. We determine the closure of the nullity profiles of common refinements. For each $d$ we construct one self-map of a closed eight-manifold. The normalized logarithms of its image orders on third homology can have arbitrary limits in $[0,1]$ simultaneously on all nonempty intersections of $d$ residual chains.
\end{abstract}

\section{What can vary above a fixed manifold?}\label{intro}

Suppose that we know the base manifold, its universal cover and even the degree of every cover in a nested sequence. How much freedom remains in the asymptotic size of integral homology? In our examples, changing the sequence of subgroups alone allows an entire interval of answers. The torsion has exponent dividing one fixed prime. Its growth comes entirely from the number of independent classes.

For a connected finite complex $X$ write $\Gamma=\pi_1(X)$ and let $X_N$ be the connected cover associated to $N\trianglelefteq\Gamma$ of finite index. Put
\[
 T_i(X_N)=\torg H_i(X_N;\mathbb Z),\qquad
 \tau_{i,p}(X_N)=\frac{\log_p|T_i(X_N)|}{[\Gamma:N]} .
\]
Here $\torg$ denotes the torsion subgroup. Our formulas count the whole torsion subgroup in the specified degree. We use the ordinary real logarithm to base $p$. Write
\[
 \bex_{i,p}(X_N)=
 \frac{b_i(X_N;\mathbb F_p)-b_i(X_N;\mathbb Q)}{[\Gamma:N]}.
\]
A residual normal $p$-chain consists of descending normal subgroups of $p$-power index with trivial intersection. We allow repeated terms except when indices are specified. We call a chain \emph{complete in index} if it starts with $\Gamma$ and its $j$-th index is $p^j$ for $j\ge0$. This does not require cofinality among all normal subgroups of $p$-power index.

\begin{mainthm}[Torsion in dimension five]\label{intro:five}
For each prime $p$ and $0<L<\infty$ there is a closed connected orientable smooth five-manifold $M$ such that for each $x\in[0,L]$ some residual normal $p$-chain complete in index satisfies
\[
 \lim_j\tau_{2,p}(M_{N_j})=\lim_j\bex_{2,p}(M_{N_j})=x .
\]
In every connected finite cover the second integral homology has torsion isomorphic to a direct sum of an even number of copies of $\mathbb Z/p$. In a six-dimensional version one obtains $\tau_{2,p}\to x$ and $\bex_{3,p}\to 2x$, with the latter equal to twice the former at each level.
\end{mainthm}

The even multiplicity in dimension five arises from the two halves of a double. It leaves no discreteness after normalization. The second Betti numbers over $\mathbb Q$ have a chain-independent normalized limit by L\"uck approximation \cite{TopLuck}. In particular the theorem also gives an interval for the mod-$p$ limits themselves.

\begin{mainthm}[Third homology]\label{intro:eight}
For the same $p,L$ there is a closed connected orientable smooth eight-manifold $Z$ such that for each $x\in[0,L]$ a residual normal $p$-chain complete in index gives
\[
 \lim_j \tau_{3,p}(Z_{N_j})=x,\qquad
 \lim_j\frac{b_3(Z_{N_j};\mathbb F_p)}{p^j}=2x .
\]
In every connected finite cover $Z'$ the group $H_3(Z';\mathbb Z)$ is finite elementary abelian and $b_3(Z';\mathbb F_p)=2\log_p|H_3(Z';\mathbb Z)|$.
\end{mainthm}

For example, one choice of $Z$ for $L=1$ realizes zero and $\sqrt2$ as normalized third mod-$p$ Betti limits on two towers with the same degree sequence $1,p,p^2,\ldots$. Both towers exhaust the same universal cover in the sense of trivial subgroup intersection. We make no assertion that these are all the possible limits, or that the manifolds are aspherical.

\subsection{The algebraic statements}

For a matrix $B$ over $\mathbb F_p[\Gamma]$ with $b$ columns write $B(Q)$ for its action on copies of the regular module of a finite quotient $Q$. Our action on functions is $(g f)(x)=f(xg)$. Set
\[
 \nu_Q(B)=\frac{\dim_{\mathbb F_p}\ker B(Q)}{|Q|}.
\]
This quantity belongs to $[0,b]$. The fixed-space argument in Lemma~\ref{pair:mono} makes it nonincreasing along a $p$-chain. The variation is across chains, with convergence on each one.

\begin{mainthm}[Simultaneous intervals]\label{intro:interval}
For each prime $p$ there are a finitely presented residually $p$ group $\Gamma$ and finite matrices $B_i$ over $\mathbb F_p[\Gamma]$ such that every point $(x_i)_{i\ge1}$ of $[0,1]^{\mathbb N}$ occurs as
\[
 \left(\lim_j\nu_{\Gamma/N_j}(B_i)\right)_{i\ge1}
\]
on one residual normal $p$-chain complete in index. Matrix sizes may grow with $i$.
\end{mainthm}

\begin{mainthm}[One element]\label{intro:scalar}
For every prime $p$ and $0<\varepsilon<1$ there are a finitely presented residually $p$ group $\Lambda$ and $u\in\mathbb F_p[\Lambda]$ with no nonzero left or right annihilator such that every number in $[0,1-\varepsilon]$ is a limit of $\nu_{\Lambda/N_j}(u)$ along a residual normal $p$-chain complete in index.
\end{mainthm}

The element can depend on $\varepsilon$. A nonzero element of support size $s$ has normalized rank at least $1/s$ once its support survives in the quotient.

The intersection results distinguish ordinary kernel dimensions from dimensions of their images. For example, one based self-map of a closed eight-manifold can have zero normalized image growth on each of two residual towers and positive growth on their connected common covers. Its square on third homology is zero on every finite cover. See Theorem~\ref{top:map} for the precise statement.

Theorems~\ref{intro:interval} and~\ref{intro:scalar} follow from Theorems~\ref{rank:intervals} and~\ref{rank:scalar}. We prove Theorems~\ref{intro:five} and~\ref{intro:eight} in Sections~\ref{top:five} and~\ref{top:eight}. Theorem~\ref{rank:order} treats common refinements, and Section~\ref{top:multi} gives the topological consequences.

\tableofcontents

\section{Background and the proof in outline}\label{top:context}

\subsection{Which approximation problem?}

There are three independent choices in the definition of a homology gradient. One chooses the space, the coefficient field and a system of covers. The question here fixes the first two. It also requires that the finite covers be normal over the base and that every nonidentity element of the fundamental group eventually be separated. This last requirement is essential. For a surjection from a free group onto another group one can pull back chains and keep all finite quotient matrices, but the entire kernel of the surjection stays in every subgroup. Such a pullback generally studies a different infinite cover.

In characteristic zero the starting point is L\"uck's approximation theorem \cite{TopLuck}. For a connected finite CW complex and a residual normal chain, normalized rational Betti numbers converge to the $L^2$-Betti numbers of the universal cover with its deck action. The theorems and questions in \cite{TopGrowth,TopSurvey} distinguish approximation of these dimensions from approximation of torsion and determinants. For a fixed base the rational numbers at finite level may have varied arithmetic behavior, but their normalized limits cannot be changed by choosing a different residual normal chain. Even transcendental $L^2$-Betti numbers occur for closed manifolds \cite{TopPSZ}. The distinction between the arithmetic nature of a limit and its dependence on the tower will be important here.

In characteristic $p$ the restriction to $p$-group quotients gives a particularly clean setting for dependence on a chain. Monotonicity ensures existence of the limit for every matrix, with no hypothesis on its entries beyond belonging to the group algebra. For the cellular chain complex over the field, the normalized $i$-th Betti number equals the number of $i$-cells of the base minus the two normalized boundary ranks. Thus the Betti limits exist as well. See Bergeron, Linnell, L\"uck and Sauer \cite{PairBLLS} for this monotonicity and results in $p$-adic analytic towers. Existence on each chain leaves open the comparison of two chains neither of which eventually refines the other.

For virtually torsion-free amenable fundamental groups see Linnell, L\"uck and Sauer \cite{TopLLS}. Fisher, Hughes and Leary \cite{TopFHL} obtain chain-independent group homology growth under their hypotheses on RFRS groups, including families of Artin kernels. The distinction between a group and a complex with that fundamental group matters. A matrix over a free group can occur in a higher cellular boundary even though a free group itself has a one-dimensional classifying space. The additional cells in our constructions are essential. In particular the examples below make no assertion of chain dependence for first Betti numbers of finitely presented groups. In degree one we use a group for which we can calculate the limit directly. For the broader degree-one question see Ershov and L\"uck \cite{TopEL} and for links between mod-$p$ homology growth and largeness see Lackenby \cite{TopLack}.

\subsection{The result used as input}

Claude \cite{PairClaude} gave two residual $p$-chains of a finitely generated free group and a fixed matrix with distinct limits. That work includes positive limits tending to zero and the passage to a finite complex. We present the algebraic input with its interpolation argument in Section~\ref{pair:part}, using also \cite{PairTanner}. We take no priority for the counterexample, the two original chains, the trace estimate, or the discovery of a nonintegral limit. Our construction uses specific features of these examples. A black-box assertion of two different limits would not by itself provide the simultaneous pair restrictions proved in Section~\ref{pair:section}.

A useful comparison is the finite-field gradient construction of Grabowski and Schick \cite{PathGS}. Among other conclusions they obtain irrational gradients in characteristic different from two and infinitely many values as the field varies for a fixed example. Here one prime is held fixed and the tower is varied. The elementary abelian lamp groups that select the equations have order a power of that very prime. The associated group algebra has nilpotents. We use the action of a monomial on the standard basis of a truncated polynomial algebra.

\subsection{Individual degrees of torsion}

Positive growth of integral torsion has several sources. Avramidi, Okun and Schreve \cite{TopAOS} compute mod-$p$ homology growth for right-angled Artin groups and exhibit differences from rational growth. Their later work \cite{TopAOS2} relates homology growth to hyperbolization and fibering. Okun and Schreve \cite{TopOS} give torsion growth calculations for complexes of groups. For vanishing results and geometric bounds see Kar, Kropholler and Nikolov \cite{TopKKN}, Sauer \cite{TopSauer}, and Ab\'ert, Bergeron, Fr\k{a}czyk and Gaboriau \cite{TopABFG}. These works show why hypotheses about the group action and the topology of the universal cover have to be retained in comparisons.

There are also distinctions of category and normalization. Nikolov \cite{TopNikolov} studies torsion in abelianizations of open subgroups of finitely presented pro-$p$ groups. Kionke \cite{TopKionke} studies $p$-adic limits of topological invariants. A recent preprint of Blanchi \cite{TopBlanchi} treats nonnormal towers and joint $p$-adic ranges. Our real normalized logarithm counts elementary summands of a discrete abelian group. The use of a $p$-chain does not change the topology in which the limit is taken.

Two recent preprints illustrate further differences. Chen \cite{TopChen} studies positive first-homology torsion growth with characteristic and cofinal towers. He and Jian \cite{TopHe} report oscillation in a single tower on a closed seven-manifold, with consequences for torsion approximation. We use neither assertion as input. Our main quantities converge on the towers we construct. Their attainable limits contain an interval. We make no claim of a continuous choice of chains. Section~\ref{top:limits} explains why the formulas for individual degrees do not amount to an alternating torsion calculation.

\subsection{How a real number enters a finite boundary}

It helps to read the construction in the order in which a prescribed real number is encoded. Suppose first that we had a family of tests indexed by positive integers. At test $i$ a choice $\epsilon_i\in\{0,1\}$ produces either zero or a fixed amount $A$ of normalized kernel. A weighted average could produce an interval if the weights are summable and
\[
 w_i\le\sum_{j>i} w_j .
\]
For example, for the weights $2^{-i}$ the choices are binary digits. We will have less regular weights and need no uniqueness of the expansion. The difficulty is that neither an infinite matrix nor infinitely many attaching maps are allowed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 box/.style={draw=ink,rounded corners=2pt,fill=ink!3,minimum height=1.14cm,text width=5.25cm,align=center},
 flow/.style={->,very thick,sea}]
\node[box] (a) at (0,0) {One congruence pair\\limits $0$ and $A$};
\node[box] (b) at (6.8,0) {Many conjugate pairs\\one choice per class};
\node[box] (c) at (6.8,-2) {One finite path system\\$b_k+A\sum_i w_i\epsilon_i$};
\node[box] (d) at (0,-2) {Free rows and block sums\\prescribed limit $x$};
\node[box] (e) at (0,-4) {Framed sphere relations\\$k=\dim\ker B(Q)$};
\node[box] (f) at (6.8,-4) {A closed five-manifold\\$|T_2|=p^{2k}$};
\draw[flow](a)--(b);\draw[flow](b)--(c);\draw[flow](c)--(d);
\draw[flow](d)--(e);\draw[flow](e)--(f);
\end{tikzpicture}
\caption{From two limits to a closed manifold. The rational term in the path count is removed before attaching cells. The doubling factor in the last step is absorbed by prescribing half the desired limit.}
\label{intro:route}
\end{figure}

\paragraph{Keeping infinitely many choices independent.}
Begin with the free product of two finite groups $U,V$ and a group of translations. For each translation $s$, the pair $U,sVs^{-1}$ generates its own copy of the starting group. We want to prescribe quotients on all these copies. Testing a word by projecting to one pair at a time cannot detect iterated commutators involving three or more factors. Instead we assign distinct lines in a two-dimensional vector space to the factors of a larger free product. The same finite matrix representation detects short mixed words and induces the original congruence kernel on every pair. We are then free to impose additional trace tests on selected pairs. It suffices for the set receiving the zero limit to be open for the pro-$p$ topology.

\paragraph{Reading the choice with finite equations.}
For a finite lamp quotient a monomial basis partitions the linear equations into systems on paths. Marks on a path give two signed distances $a,b$. The unknowns travel by one translation on the first segment and another on the second. After elimination the path sees the pair with $s=t_1^at_2^b$. The pair of distances can be arbitrarily large, although the equations only read adjacent sites. The frequencies are determined by the span of $0,a,a+b$. Congruence classes of distance pairs permit independent choices and have sufficiently small weights for the subsum argument. A finite residue test selects a separate subfamily for each desired coordinate. This gives countably many outputs on one chain.

\paragraph{Removing the cost of incomplete paths.}
A path can have no marks at all. It can also have several marks of the same type. Their combined residual contribution is rational because a finite record suffices to compute its average. The generic row theorem shows how to enforce the operation $v\mapsto(v-a)_+$ for any positive integer $a$. The intuitive idea of adjoining $a$ generic equations requires a proof over a finite field, uniformly in the tower. We realize a nonzero polynomial minor by cyclic translations of large $p$-power order. The minor need not become invertible. Almost full normalized rank suffices.

\paragraph{Closing the space.}
The matrix now has the required nullity. In degree two the relation matrix is obtained by transposing, inverting labels and adjoining $p$ times the identity. A collection of tubed parallel spheres realizes its columns. The double of the resulting five-dimensional handlebody has two copies of the torsion as an abstract abelian group. In the other construction a cone between Moore spaces realizes a kernel and a cokernel in adjacent degrees. This produces finite third homology and also permits observation of coordinate images by one fixed self-map, as in Theorem~\ref{top:map}.

\subsection{A normalization check}

The following table records what the algebraic kernel contributes in the three main dimensions. Let $B$ have $a$ rows, put $k=\dim\ker B(Q)$, $n=|Q|$, and let $d_1$ be the number of cyclic factors of first homology divisible by $p$. In the last row $B$ is square.
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
Dimension & Group measured & $\log_p$ torsion order & Betti excess\\
\midrule
5 & $H_2$ & $2k$ & $(2k+d_1)/n$\\
6 & $H_3$ & $k$ & $2k/n$\\
8 & $H_3$ & $k$ & $2k/n$\\
\bottomrule
\end{tabular}
\end{center}
The identical last two entries conceal different rational ranks, respectively $2an$ and zero. In the first row $d_1/n$ tends to zero by Lemma~\ref{top:first}. The distinction between elementary torsion and arbitrary primary torsion matters here. A cyclic summand of order $p^e$ would contribute $e$ to the logarithm and only one to the dimension modulo $p$.

\section{Two congruence filtrations on a free product}\label{pair:part}

We require a matrix whose limiting nullity takes two values, together
with a particular description of the kernels giving those values.
The distinction matters when we subsequently impose many conditions
on subgroups that have a common factor. We give the details of the
construction of Claude \cite{PairClaude}, including its interpolation
argument from \cite{PairTanner}. The simultaneous realization on pairs
will begin in Section~\ref{pair:section}.

For a finite-index normal subgroup $J$ of a group $E$ let
$\nu^E_J(B)$ denote the dimension of the kernel on functions on $E/J$,
divided by $[E:J]$. We use the action
\[
 (g\varphi)(x)=\varphi(xg).
\]
We sometimes keep the superscript even when the choice of the group
is clear, because two different normalizations arise in the same proof.
If $H\le E$ and $B$ is over the group algebra of $H$, then
\begin{equation}\label{pair:restriction}
 \nu^E_J(B)=\nu^H_{J\cap H}(B).
\end{equation}
Indeed, each left coset of the image of $H$ in $E/J$ gives a separate
copy of the regular equations over $H/(J\cap H)$. This assertion
requires no bound on the index of $H$ in $E$.

\begin{lemma}[Monotonicity and interpolation of indices]\label{pair:mono}
In characteristic $p$, if $J'\subseteq J$ are finite-index normal
subgroups of $E$ and $J/J'$ is a $p$-group, then
$\nu^E_{J'}(B)\le \nu^E_J(B)$. For a descending residual chain of
normal subgroups of $p$-power index in an infinite group, one can
insert normal subgroups, omit repetitions, and adjoin the whole group
at the start to obtain indices exactly $p^j$ for $j\ge0$. All limiting
normalized nullities are preserved simultaneously.
\end{lemma}

\begin{proof}
We recall the fixed-space argument underlying monotonicity in
$p$-towers \cite{PairBLLS,PairClaude}. The left translations by
$J/J'$ act on the solutions upstairs since they commute with all the
operators in the equations. Fixed solutions are precisely pullbacks
of solutions downstairs. If a finite $p$-group $P$ acts linearly on a
finite-dimensional space $V$ in characteristic $p$, then
\[
 \dim V\le |P|\dim V^P.
\]
For a generator $c$ of a central subgroup of order $p$, the operator
$c-1$ has $p$-th power zero. Its Jordan blocks have length at most $p$,
so $\dim V\le p\dim V^{\langle c\rangle}$. Apply induction to the action
of the quotient on that fixed space. This proves the inequality, which
gives the desired comparison after division by the orders.

For the interpolation assertion, $E/J'$ is itself a finite $p$-group.
Each nontrivial normal subgroup in it contains a central subgroup of
order $p$, by counting the orbits of conjugation. Successively quotient
by such subgroups inside $J/J'$ and lift back to $E$. This gives
normal intermediate groups with index $p$ at every step. The original
indices are unbounded by residuality and infinitude. On each inserted
segment the values for any matrix lie between the original endpoint
values. The same interpolation therefore works for every matrix.
\end{proof}

\subsection{The input with its two ambient groups}

Fix $p$, let $h=p^3$, $q=h^2$, $d=2h$, and put $k=\mathbb F_q$.
In particular $q/p>d$, including for $p=2$. Take two copies $U,V$
of the additive group of $k$, writing $u(a),v(b)$ for their elements,
and set
\[
 L=U*V,\qquad H=\ker(L\longrightarrow U\times V).
\]
We write $[g,g']=gg'g^{-1}(g')^{-1}$. A free basis for $H$ is
\[
 \gamma_{ab}=[u(a),v(b)]\quad(a,b\ne0).
\]
Indeed, the free product tree has vertices $L/U$ and $L/V$ and edges
indexed by $L$ with the natural incidences \cite{PairSerre}. The
action of $H$ on this tree has trivial stabilizers, and the quotient is
the complete bipartite graph with edge set $k^2$. Edges incident to
either zero vertex form a spanning tree. The elementary rectangles
based on these edges give the commutators, with orientation chosen by
traversing from the edge at the origin through the $U$-step first.
Equivalently, with representatives $v(b)u(a)$ for $H\backslash L$,
right $U$-steps contribute the identity in Schreier rewriting and the
$V$-steps from $(a,0)$ contribute the displayed commutators.

Let $E_{ij}$ be the two-by-two matrix units. Over the polynomial ring
$k[z]$ put
\begin{equation}\label{pair:embedding}
 u(a)\longmapsto I+a^h z E_{12},\qquad
 v(b)\longmapsto I+b z E_{21}.
\end{equation}
The maps on the two factors are homomorphisms by additivity of the
$h$-power map and square-zero multiplication. Their free product
is injective. In a reduced word of syllable length $l>0$ the
coefficient of $z^l$ is a nonzero scalar times an alternating product
of the two off-diagonal units, and is nonzero.

Let $N_m$ be the kernel after reduction modulo $z^m$, for $m\ge2$.
The image is a finite $p$-group since the successive quotients of the
filtration by congruence to $I$ modulo powers of $z$ embed in additive
matrix groups over $k$. Reading the coefficient of $z$ gives $N_2=H$.
The intersection of all the $N_m$ is trivial. For the field trace
$\tau:k\to\mathbb F_p$, let $\pi:L\to L$ apply $\tau$ to both
additive parameters. Define
\[
 K_0=L,\qquad K_i=\pi^{-1}(N_i)\quad(i\ge2).
\]
The trace is onto since its defining additive polynomial has degree
less than $q$ and is nonzero. The image of $\pi$ is therefore
$C_p*C_p$. In particular it is infinite, so $[L:K_i]$ tends to
infinity by the residuality of the congruence kernels.

\begin{theorem}[Congruence input of Claude {\cite{PairClaude}}]\label{pair:seed}
There is a finite matrix $B$ over $\mathbb F_p[H]$ with
\[
 \lim_{m\to\infty}\nu^H_{N_m}(B)=A\ge1,\qquad
 \lim_{m\to\infty}\nu^H_{N_m\cap K_m}(B)=0.
\]
Both chains are normal in $L$, have $p$-power index, and the second
is contained in the first at each level. Moreover the numbers
\[
 a_i=\lim_{m\to\infty}\nu^H_{N_m\cap K_i}(B)
 \qquad(i=0,2,3,\ldots)
\]
satisfy $a_0=A$, $a_i>0$ and $a_i\to0$ as $i\to\infty$.
\end{theorem}

\subsection{Equations and the trace bound}

For $J\triangleleft L$ of finite index contained in $H$ let $S_J$
be the space of functions $f:L/J\to k$ such that for every $g$
both functions
\[
 t\longmapsto f(gu(t)),\qquad t\longmapsto f(gv(t))
\]
on $k$ have representatives of degree at most $d$. Translation
preserves this constraint. Its expression in the coordinates of
$H/J$ has a useful uniform form. For $w\in H/J$ use
\[
 f(wv(b)u(a))=\sum_{l=0}^d a^l X_{b,l}(w),\qquad
 f(wu(a)v(b))=\sum_{l=0}^d b^l Y_{a,l}(w).
\]
The first expression parametrizes the $U$-cosets and the second the
$V$-cosets. Each parametrization counts each point once by the map
to $U\times V$. Matching values amounts to the equations
\begin{equation}\label{pair:seedmatrix}
 \sum_{l=0}^d b^l Y_{a,l}-
 \gamma_{ab}\sum_{l=0}^d a^l X_{b,l}=0
 \qquad(a,b\in k),
\end{equation}
where $\gamma_{ab}=1$ for $ab=0$. In fact
$u(a)v(b)=\gamma_{ab}v(b)u(a)$. Uniqueness of polynomial coefficients
in degree less than $q$ identifies $S_J$ with this kernel. Its matrix
over $k[H]$ is independent of $J$.

If $J\subseteq K_i$, restriction to $K_i/J$ is injective on $S_J$.
Suppose $f$ vanishes on a coset of $K_i/J$. For a point $g$ in that
coset, all the points $gu(t)$ and $gv(t)$ with $\tau(t)=0$ remain
there. There are $q/p>d$ such parameters, so both polynomials vanish
identically. The translates of the coset by all elements of $U,V$
are again cosets by normality. Induction on words propagates vanishing
everywhere. Consequently
\begin{equation}\label{pair:upper}
 \frac{\dim_k S_J}{[H:J]}\le
 \frac{[K_i:J]}{[H:J]}=\frac{q^2}{[L:K_i]} .
\end{equation}

\subsection{Interpolation on the congruence quotients}

We now prove the complementary assertion that restriction from
$S_{N_m}$ to all functions on $H/N_m$ is surjective. This is the
interpolation step in \cite{PairClaude,PairTanner}. The use of
low-degree restrictions along matrix lines also occurs in
\cite{PairDLZ}. Here one needs a bound independent of the degree of
a polynomial representing the prescribed data.

Fix $m$. Expand multiplication on $k[z]/(z^m)$ in a $k$-basis.
This realizes $L/N_m$ as matrices of size $2m$ over $k$. Denote the
two matrices representing $zE_{12},zE_{21}$ by $P,Q$, respectively,
and set
\[
 U(x)=I+x^hP,\qquad V(y)=I+yQ
\]
for indeterminates $x,y$. They are additive one-parameter groups by
$P^2=Q^2=0$. The letters $U,V$ with arguments here refer to matrices
rather than abstract factors.

\begin{lemma}\label{pair:translate}
There is a matrix $W$ over $k[[x,y]]$ with constant term $I$ such
that any monomial $x^i y^j$ occurring in any entry satisfies
\begin{equation}\label{pair:cone}
 i\le h+dj,\qquad j\le1+di .
\end{equation}
For every $t\in k$ one has
\[
 W(x+t,y)=U(t)W(x,y),\qquad
 W(x,y+t)=V(t)W(x,y).
\]
These substitutions take place in $k[x][[y]]$ and $k[y][[x]]$,
respectively.
\end{lemma}

\begin{proof}
Set $T=U(x-x^q)V(y-y^q)$ and write $T_r=T(x^{q^r},y^{q^r})$.
Since $T_r-I$ has order at least $q^r$ in $(x,y)$, the ordered
products $T_{n-1}\cdots T_0$ converge in the two-variable power
series ring. Define $W$ to be that limit. Translation by a nonzero
constant cannot in general be applied to such a limit. Two different
factorizations supply the needed stronger convergence.

First set $C=U(x)V(y-y^q)U(-x)$. We have
\[
 T=U(-x^q) C U(x),\qquad
 C-I=(y-y^q) U(x) Q U(-x).
\]
The right hand side is divisible by $y$ and has $x$-degree at most
$2h=d$. Thus the monomials of $C$ satisfy $i\le dj$. This inequality
persists under simultaneous $q$-power substitution and under
multiplication. With the same subscripting as for $T$, cancellation
of the adjacent $U$-factors gives
\[
 T_{n-1}\cdots T_0
   =U(-x^{q^n}) C_{n-1}\cdots C_0 U(x).
\]
The leading factor tends to $I$ in the two-variable topology.
The product of the $C_r$ converges even in $k[x][[y]]$, because
$C_r-I$ is divisible by $y^{q^r}$. This yields the first bound in
\eqref{pair:cone}. Substituting $x+t$ conjugates each $C_r$ by
$U(t)$, since $t^{q^r}=t$. The final $U(x)$ becomes $U(t)U(x)$,
so the product transforms as required.

For the other variable put $C'=V(y^q)U(x-x^q)V(-y^q)$. Then
\[
 T=V(-y^q) C' V(y),\qquad
 C'-I=(x-x^q)^h V(y^q)P V(-y^q).
\]
Every nonconstant term here has $x$-exponent at least $h$ and
$y$-exponent at most $2q=dh$. This gives $j\le di$ before multiplying
by the final $V(y)$. The same cancellation now gives
$W=\lim_n C'_{n-1}\cdots C'_0 V(y)$ in $k[y][[x]]$ because
$C'_r-I$ is divisible by $x^{hq^r}$. Translation of $y$ by $t$
conjugates the factors $C'_r$ by $V(t)$, proving the remaining identity
and bound.
\end{proof}

\begin{proposition}\label{pair:onto}
Every function $H/N_m\to k$ extends to an element of $S_{N_m}$.
\end{proposition}

\begin{proof}
Choose a polynomial $\varphi$ in the matrix entries representing
the given function on the finite set $H/N_m$. For example, a point
indicator is obtained by taking the product over coordinates of
$1-(X-c)^{q-1}$ with the corresponding coordinate values $c$.
Let $D_0$ bound its total degree. Fix a power $R$ of $q$ greater
than $hD_0$. For $g\in L/N_m$ of position $(a,b)$ in $U\times V$,
define $f(g)$ by first taking the representative of
\[
 \varphi(gW(x,y))\pmod{(x^R,y^R)}
\]
of degree less than $R$ separately in $x,y$, and then evaluating
at $(-a,-b)$. At position $(0,0)$ this is precisely $\varphi(g)$.

For the row test choose $g$ of position $(0,b)$. Every row has
such a representative. Truncate only in $y$ and substitute $-b$
to obtain a polynomial $\psi(x)$ from $\varphi(gW(x,y))$.
By \eqref{pair:cone} every contributing monomial has
$i\le hD_0+dj$ since each product contains at most $D_0$ entries
of $W$. Therefore
\[
 \deg\psi\le hD_0+d(R-1)<(d+1)R.
\]
Replacing $g$ by $gu(t)$ changes this polynomial to $\psi(x+t)$
by Lemma~\ref{pair:translate}. It remains to truncate in $x$ and
substitute $-t$. With $X=x+t$ this is taking the remainder modulo
$(X-t)^R=X^R-t$ and evaluating it at $X=0$. If
$\psi(X)=\sum_j c_j X^j$, the resulting value is
\[
 f(gu(t))=\sum_{l=0}^{d} c_{lR}t^l.
\]
Indeed exponents not divisible by $R$ leave a positive power of $X$
in the remainder. This proves the row test. For the column test
begin at position $(a,0)$, truncate first in $x$ and evaluate at
$-a$. The second bound of \eqref{pair:cone} gives degree at most
$D_0+d(R-1)<(d+1)R$ in $y$, so division by $Y^R-t$ after the
translation $Y=y+t$ gives degree at most $d$ in $t$ again.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pair:seed}]
Over $k$ the normalized kernel on $N_m$ is at least one by
Proposition~\ref{pair:onto}. For $J=N_m\cap K_i$ every solution
on $N_m$ pulls back to a solution on $J$, and
$[N_m:J]\le[L:K_i]$. Together with \eqref{pair:upper} this gives
\[
 \frac1{[L:K_i]}\le\frac{\dim_k S_{N_m\cap K_i}}{[H:N_m\cap K_i]}
 \le\frac{q^2}{[L:K_i]} .
\]
For fixed $i$ take limits in $m$ using Lemma~\ref{pair:mono}.
For $i=m$ the upper bound goes to zero. Finally replace each
scalar coefficient of \eqref{pair:seedmatrix} by the matrix of
multiplication in a fixed $\mathbb F_p$-basis of $k$. Group
translations commute with this change. The new kernel is the
old vector space over the smaller field, so the normalized
dimensions are multiplied by $[k:\mathbb F_p]=6$. The resulting
matrix is $B$.
\end{proof}

\section{Simultaneous congruence quotients on overlapping pairs}
\label{pair:section}

Let $S$ be a finitely generated residually $p$ group and form
$D=U*V*S$. For $s\in S$ write
\[
 L_s=\langle U,sVs^{-1}\rangle,\qquad
 H_s=\ker(L_s\to U\times V).
\]
Here the map on the second factor sends $svs^{-1}$ to $v$. By the
normal form theorem $L_s$ is identified with $L$ by fixing $U$
and transporting $V$ by $s$. Write $B_s$ for the transported matrix
of Theorem~\ref{pair:seed}. Its entries are fixed linear combinations
of words in the commutators
\[
 [u,svs^{-1}],\qquad u\in U,\quad v\in V.
\]

For a single $s$ one could project to two factors of a free product
and test their interaction. Imposing only such projections loses words
involving several factors. For example the commutator of $[u,v]$
with a third letter from a third free factor dies on every projection
onto at most two of the three factors. On the other hand, intersecting
the desired kernels with arbitrary residual quotients can lower the
positive nullities. Our construction separates mixed words while
retaining exact congruence kernels on each pair.

A set in $S$ is pro-$p$ open if each of its points lies in a coset
of a normal subgroup of $p$-power index contained in the set.
Put $I=\{0,2,3,\ldots\}\cup\{\infty\}$, in the indicated order,
and $a_\infty=0$.

\begin{theorem}[Independent congruence depths]\label{pair:realize}
For every function $\delta:S\to I$ such that
$\{\delta\ge i\}$ is pro-$p$ open for each finite $i\ge2$, there
is a residual normal $p$-chain $R_j$ in $D$ with finite quotients
$D_j=D/R_j$ satisfying
\[
 \lim_{j\to\infty}\nu^D_{R_j}(B_s)=a_{\delta(s)}
 \quad\text{for every }s\in S.
\]
The map $D\to U\times V$ killing $S$ factors through every $D_j$.
In particular $U$ and $V$ embed in the quotients. For an arbitrary
pro-$p$ open set $O\subset S$ one can realize the limit zero
on $O$ and $A$ on its complement.
\end{theorem}

\subsection{Separating a finite collection of factors}

For a finite $p$-group $P$ let
\[
 T_P=*_{x\in P}(U_x*V_x)
\]
be the free product of the indicated copies. Left translation of
the subscripts defines a $P$-action. Identify each cross pair
$U_x*V_y$ with $L$, in that order.

\begin{lemma}\label{pair:lines}
For every $j\ge2$ there is a $P$-invariant normal subgroup
$C\triangleleft T_P$ of $p$-power index with
\[
 C\cap(U_x*V_y)=N_j\qquad(x,y\in P)
\]
under the pair identifications. It contains no nonidentity word of
reduced syllable length less than $j$.
\end{lemma}

\begin{proof}
Over a finite extension $k'$ of $k$ choose $2|P|$ distinct lines in
$(k')^2$, one for each individual factor. For a line $l$ choose a
nonzero operator $E_l$ with image and kernel both $l$. It is the
composition of the quotient onto $(k')^2/l$ and an isomorphism from
that quotient to $l$ followed by inclusion. In particular $E_l^2=0$.
On a factor with line $l$ use
\[
 a\longmapsto I+a^h z E_l\quad\text{on a copy of }U,\qquad
 b\longmapsto I+bz E_l\quad\text{on a copy of }V.
\]
As in \eqref{pair:embedding}, these define a homomorphism, now on
$T_P$, into a finite $p$-group after reduction modulo $z^j$.
The product of the operators for consecutive syllables of a reduced
word is nonzero. In fact, from right to left, each operator takes
the preceding image line isomorphically to its own line because its
kernel is different. The top-degree coefficient of the word
therefore survives whenever its length is less than $j$.

For a cross pair choose a basis adapted to its two lines. The two
operators have matrices $cE_{12}$ and $eE_{21}$ for nonzero $c,e$.
Choose $\lambda$ with $\lambda^2=ce$ in a further finite extension.
Conjugation by $\operatorname{diag}(\lambda/c,1)$ changes both
multipliers to $\lambda$. Hence this representation of the pair is
the original one after extending scalars and applying the automorphism
$z\mapsto\lambda z$ of the truncated polynomial algebra.
Neither operation changes its kernel. This argument works in
characteristic two as well. Intersect the kernel with all its
translates under $P$. Each translate induces exactly the same kernel
on every pair by the calculation just made. The intersection is
invariant, has $p$-power index by the map into a product of finite
$p$-groups, and retains the separation of short words.
\end{proof}

We can now alter the map on some pairs without changing it on the
others. Given any $b:P\to\{0,2,\ldots,j\}$, impose in addition,
for each $(x,y)\in P^2$, the kernel of
\[
 T_P\longrightarrow U_x*V_y\simeq L
             \longrightarrow L/K_{b(x^{-1}y)},
\]
where the first arrow kills all other factors. Call the intersection
of $C$ with these kernels $C_b$. Under simultaneous left translation
of $x,y$, the relative label $x^{-1}y$ stays fixed, so $C_b$ is
$P$-invariant. A projection for a different pair uses at most one
of the factors of $U_x*V_y$, and therefore kills its subgroup $H$.
Since $N_j\subset H$, we obtain the exact identity
\begin{equation}\label{pair:cross}
 C_b\cap(U_x*V_y)=N_j\cap K_{b(x^{-1}y)}.
\end{equation}
This explains why even pairs sharing one entire finite factor can
carry different choices.

\subsection{Passing from the finite construction to a chain}

\begin{proof}[Proof of Theorem~\ref{pair:realize}]
Choose nested finite $p$-quotients $P_j$ of $S$ cofinal among its
finite $p$-quotients. Such a sequence exists by finite generation,
by taking finite intersections of an enumeration of the kernels.
Write $\sigma_j:S\to P_j$ for the maps. For $y\in P_j$ set
\[
 b_j(y)=\max\bigl(\{0\}\cup
 \{i:2\le i\le j,\ \sigma_j^{-1}(y)\subseteq\{\delta\ge i\}\}\bigr).
\]
For fixed $s$ the values $b_j(\sigma_j(s))$ increase weakly to
$\delta(s)$. Indeed, the fiber through $s$ shrinks and, for every
finite $i\le\delta(s)$ with $i\ge2$, openness puts a whole fiber
inside $\{\delta\ge i\}$ at some finite stage.

Map $D$ onto $T_{P_j}\rtimes P_j$ by placing $U,V$ at the identity
and using $\sigma_j$ on $S$. The map is onto since conjugation by
the shift group gives all the other copies. Follow it with the map to
\[
 (T_{P_j}/C_{b_j})\rtimes P_j .
\]
This is a finite $p$-group. Also use the fixed projection to
$U\times V$. Take $R_j$ to be the intersection of all kernels
through stage $j$. We start the construction at $j=2$. Within $L_s$
the two factors go to $U_1,V_{\sigma_j(s)}$. The extra projection
kills $H_s$, and by \eqref{pair:cross} the kernels induced on this
pair already descend. Hence in the coordinates of $L$,
\begin{equation}\label{pair:exact}
 R_j\cap L_s=N_j\cap K_{b_j(\sigma_j(s))}.
\end{equation}

For residuality a nontrivial projection to $S$ is eventually detected.
The kernel of projection onto $S$ is the free product of the copies
$U_s,V_s$ indexed by $S$. Indeed the corresponding semidirect product
maps back to $D$ by conjugating the original factors by their indices,
and the two homomorphisms are inverse on generators. A fixed nonempty
reduced word in this kernel has only finitely many labels. For large
$j$ distinct labels in this finite set stay distinct in $P_j$, so
the word remains reduced and its length is less than $j$.
Lemma~\ref{pair:lines} detects it.

Finally use \eqref{pair:restriction} to evaluate the normalized
nullities on $H_s$. For finite $\delta(s)$ the depth on the right
of \eqref{pair:exact} is eventually constant. For infinite depth,
each fixed $i\ge2$ eventually gives an upper bound
$\nu^H_{N_j\cap K_i}(B)$ by Lemma~\ref{pair:mono}. The limsup is
therefore bounded by every $a_i$, hence zero. The special case of
$O$ follows by taking depth infinity on $O$ and zero elsewhere.
\end{proof}

\begin{corollary}[Synchronized choices]\label{pair:sync}
Fix a sequence of pairwise disjoint clopen sets $O_i$ in $S$,
each pulled back from a finite $p$-quotient. For any binary sequence
$e=(e_i)$ choose limit $Ae_i$ on $O_i$ and $A$ elsewhere.
The chains can be chosen so that for every nonempty family of
sequences we have at every stage
\[
 \bigcap_{\alpha} R_j(e^\alpha)
 =R_j\bigl((\min_\alpha e_i^\alpha)_i\bigr).
\]
\end{corollary}

\begin{proof}
Refine the quotient $P_j$ in advance to recognize the first $j$
sets. Use exactly the same short-word tests and shift quotients for
all sequences. For $b_j$ take $j$ on the recognized sets $O_i$,
$i\le j$, with $e_i=0$ and zero elsewhere. At any fixed point
these depths are nondecreasing. Equation~\eqref{pair:exact} gives
the prescribed limits. At each level, apart from tests common to all
sequences, a kernel is an intersection of tests indexed by the
zero bits. Intersecting over the family therefore takes the union
of those tests. This identity persists on intersecting through the
preceding stages.
\end{proof}

\subsection{A free group and one orbit of matrices}

The preceding construction gives independent data on a free group
as long as one is willing to vary the matrix within a single orbit.
In this application the countably many positive limits from
Theorem~\ref{pair:seed} are useful.

\begin{corollary}\label{pair:orbit}
There exist a finitely generated free group $F$, an injective
endomorphism $\theta$ of $F$, a finite matrix $M$ over
$\mathbb F_p[F]$, and an infinite compact set
$\mathcal C\subset[0,\infty)$ with zero as an accumulation point
such that every sequence $(x_k)_{k\ge0}$ in $\mathcal C$ satisfies
\[
 \lim_{j\to\infty}\nu^F_{J_j}(\theta^k M)=x_k\qquad(k\ge0)
\]
for some single residual normal chain $(J_j)$ of indices $p^j$ in
$F$. The endomorphism acts on group labels in all entries.
\end{corollary}

\begin{proof}
Take $S=\langle t\rangle$ infinite cyclic, and
$F=\ker(D\to U\times V)$, with $t$ sent to the identity.
This is a finite-index subgroup and is free. In fact it meets every
conjugate of $U,V$ trivially, and the intersections with conjugates
of $S$ are free. Apply the subgroup theorem for free products
\cite{PairSerre}. The map fixing $U,V$ and sending $t$ to $t^p$
preserves $F$ and is injective by reduced words. Its restriction
is the desired $\theta$.

Use $M=B_t$ and $\mathcal C=\{a_i:i\in I\}$. All coefficients of
$B_s$ lie in the group algebra of $F$ because $H_s\le F$.
The alphabet is infinite and compact by Theorem~\ref{pair:seed}.
Choose $i_k$ with $a_{i_k}=x_k$. Define the depth on the nonidentity
powers $t^n$ by $\delta(t^n)=i_{v_p(n)}$, where $v_p$ denotes the
$p$-adic valuation, and set $\delta(1)=0$. The prescribed superlevel
sets are unions of shells determined by congruences modulo powers
of $p$. They are open even when they accumulate at the identity.
Now $\theta^k M=B_{t^{p^k}}$ and the chain from
Theorem~\ref{pair:realize} lies in $F$. Equation~\eqref{pair:restriction}
preserves each normalized value on passing to $F$.
Lemma~\ref{pair:mono} supplies the desired indices.
\end{proof}

There is also a simultaneous version indexed by a rooted tree.
Choose $S$ free on $t,z_0$ and form $F$ as above. For
$0\le i<p$ let $\theta_i$ be induced by the map fixing $U,V,z_0$
and sending $t$ to $t^p z_0^i$. These maps are injective since
$t^p,z_0$ freely generate their subgroup and replacing the first
generator by its product with a power of the second preserves a free
basis. For a word $w=(i_1,\ldots,i_k)$ use the composition
$\theta_{i_1}\circ\cdots\circ\theta_{i_k}$. The image of $t$ in
the abelianization of $S$ then has coordinates
\[
 \left(p^k,\ i_k+p i_{k-1}+\cdots+p^{k-1}i_1\right).
\]
For the empty word the coordinates are $(1,0)$. The sets where the
first coordinate has valuation $k$ and the second has the displayed
residue modulo $p^k$ are pairwise disjoint and pulled back from finite
$p$-quotients. Assign a depth independently on each such set and
zero elsewhere. The same argument realizes every labeling of the
vertices by $\mathcal C$ along one chain. These assertions use
different evaluations of a matrix. The interval argument below
requires a further construction to combine many pair evaluations
in the nullity of a single fixed matrix.

\section{A fixed system reading infinitely many translations}
\label{path:start}

The pair construction offers two limiting nullities at each of many
translates. To use these choices in topology, the number of equations
and unknowns has to be fixed before a chain is chosen. Taking a
direct sum over the translates would produce an infinite cellular
boundary. We encode the translates by distances on a cycle. Its
length increases along the chain, but the equations use only a
single step of the cycle.

\begin{theorem}[Simultaneous translated intervals]\label{path:translated}
For each prime $p$ there are a finitely presented residually $p$
group $\Delta$, finite matrices $M_k$ over $\mathbb F_p[\Delta]$
and nonnegative rational numbers $b_k$, indexed by $k\ge1$, with
the following property. Given any sequence $(x_k)_{k\ge1}$ in $[0,1]$,
there is one descending normal chain $(N_j)$ of $p$-power index in
$\Delta$ with trivial intersection such that for all $k$,
\[
 \lim_{j\to\infty}
 \frac{\dim_{\mathbb F_p}\ker M_k(\Delta/N_j)}
 {|\Delta/N_j|}=b_k+x_k.
\]
The group, matrices and rational numbers are fixed independently of
the sequence. The matrix sizes may depend on $k$.
\end{theorem}

On a path with three distinguished vertices one can transport
an unknown across two distances and compare the result with another
unknown. A pair of such comparisons implements conjugation by a
translation. The three vertices will be supplied by independent
sets of marks. Paths with missing or repeated marks also occur, and on
some of them there are many unconstrained variables. Their limiting
contribution is the rational term. Paths with one mark of each kind
supply all the adjustable terms. An important feature of the argument
is that the uncontrolled part of a path with repeated marks has small
\emph{dimension}, even though the probability of such a path does
not tend to zero.

In this construction write $\nu_Q(C)=\dim\ker C(Q)/|Q|$ for
a matrix $C$ acting on copies of the regular module of a finite
group $Q$. We divide by the order of the group even when $C$ has
many columns. If the coefficients act through a subgroup of $Q$, we
can evaluate on that subgroup with its own normalization. Indeed,
with the action $(g f)(y)=f(yg)$ the left cosets of the subgroup
give identical independent systems.

\subsection{The input from pairs}

Use the groups $U,V$ and matrix $B$ from Theorem~\ref{pair:seed}.
Take
\[
 D=U*V*\mathbb Z^2,\qquad
 T(a,b)=t_1^a t_2^b\quad ((a,b)\in\mathbb Z^2),
\]
where $t_1,t_2$ are the standard generators of $\mathbb Z^2$.
The matrix $B_{a,b}$ is obtained from $B$ by fixing $U$ and
substituting $T(a,b)vT(a,b)^{-1}$ for $v\in V$.

Consider a partition of $\mathbb Z^2$ into congruence classes $C_i$,
each given by one pair of residues modulo a power of $p$, with the
modulus allowed to vary with $i$. Give each class a bit
$\epsilon_i$. The union of the zero classes is open in the pro-$p$
topology. Apply Theorem~\ref{pair:realize} to get finite $p$-group
quotients $D_j$ along a residual normal chain in $D$ such that
\begin{equation}\label{path:pairlimit}
 \lim_j\nu_{D_j}(B_{a,b})=A\epsilon_i
 \quad\text{if }(a,b)\in C_i,\qquad A\ge1.
\end{equation}
We will choose the partition later. The equations use no modulus
from this partition.

Two further properties will be used. The restriction of the quotient
map to $U$ is injective for all sufficiently large $j$, since $U$
is finite. Also, for every nonzero integer $d$, the orders in $D_j$
of
\[
 t_1^d,\quad t_2^d,\quad t_1^d t_2^{-d}
\]
tend to infinity. Indeed these elements have infinite order in $D$,
and bounded orders in nested quotients would put a fixed positive
power in the intersection. No estimate uniform in $d$ is needed.

\subsection{Finitely presented groups containing the required lamps}

The restricted wreath product of a finite elementary abelian group
by $\mathbb Z$ has finite cyclic quotients in which the lamps at
different sites are independent. We need these very quotients to be
induced by a chain in a finitely presented group. The general
metabelian embedding theorem is due to Baumslag
\cite{PathBaumslag}. For examples of finite-lamp subgroups in
presentations of this type see Kassabov and Riley
\cite{PathKassabovRiley}. The choice of polynomial below ensures that
the second action has $p$-power order on every prescribed lamp fold,
including at $p=2$.

\begin{lemma}\label{path:embedding}
For each integer $b_0\ge1$ there is a finitely presented metabelian
group $\Lambda$ containing
\[
 W=(C_p)^{b_0}\wr\mathbb Z
\]
and a normal residual chain with finite $p$-group quotients $\Lambda_j$
whose restriction to $W$ is the fold onto
\[
 W_j=(C_p)^{b_0}\wr(\mathbb Z/p^j\mathbb Z).
\]
The fold sums the lamps over each residue class of sites.
\end{lemma}

\begin{proof}
Write
\[
 f=1-x+x^2,\qquad
 R=\mathbb F_p[x,x^{-1},f^{-1}],\qquad
 \Lambda=R^{b_0}\rtimes \langle s,t\rangle ,
 \quad \langle s,t\rangle\cong\mathbb Z^2.
\]
The two actions on the additive module are multiplication by $x$
and $f$, respectively. Use one generator $c_i$ per standard basis
vector of the module. The elements $s,c_1,\ldots,c_{b_0}$ generate
the claimed wreath product, since the Laurent monomials in each
coordinate are linearly independent.

For clarity write $ {}^g c=gcg^{-1}$, with conjugation to the left.
A presentation on $s,t,c_1,\ldots,c_{b_0}$ consists of
\begin{align*}
 [s,t]&=1,\qquad c_i^p=1,\\
 [c_i,{}^{s^d}c_l]&=1\qquad (-2\le d\le2),\\
 {}^t c_i&=c_i({}^s c_i)^{-1}{}^{s^2}c_i
\end{align*}
for all indicated generator indices. These relations hold in the
given model. Conversely, in the presented group put
$c_{i,a}={}^{s^a}c_i$. Suppose lamps at all distances less than $n$
commute, with $n>2$. Conjugate $[c_{i,0},c_{l,n-2}]=1$ by $t$.
The two resulting products have positions $0,1,2$ and $n-2,n-1,n$.
Every cross pair commutes by induction except possibly the pair at
$0,n$. The internal pairs commute too. Canceling the other factors
establishes the desired commutation at distance $n$. This works for
all $i,l$, including when the two triples overlap. Translation
and interchange of the two lamps complete the induction.

Thus the subgroup $P$ generated by the $c_{i,a}$ is abelian of
exponent dividing $p$, and $tPt^{-1}\subseteq P$. Its normal
closure is the union of $t^{-r}Pt^r$ for $r\ge0$, since this union
is also invariant under $s$. Modulo it the presented group maps
isomorphically to the two shifts. On $P$ the map to the proposed
model is injective by linear independence of Laurent monomials.
Conjugating into $P$ proves injectivity on the union as well.
Surjectivity follows by clearing the denominator $f^r$ of any
module element.

For $m=p^j$ reduce the module modulo $x^m-1$ and both shifts
modulo $m$. In characteristic $p$,
\[
 x^m-1=(x-1)^m,\qquad f^m=1-x^m+x^{2m}\equiv1\pmod{x^m-1}.
\]
Consequently the second shift has order dividing $m$,
and localization leaves the cyclic module
$\mathbb F_p[x]/(x^m-1)$ unchanged. Its basis indexed by residues
shows that restricting to $W$ gives precisely the fold. The resulting
semidirect product is a $p$-group. Divisibility of the periods gives
the quotient maps between levels. Nonzero shifts survive eventually,
and a nonzero module entry survives after clearing denominators
because a nonzero polynomial of fixed degree cannot be divisible by
$x^m-1$ for arbitrarily large $m$.
\end{proof}

\subsection{Independent equations in the defining characteristic}
\label{path:gate}

In the spectral theory of lamplighters a random finite cluster can
appear after averaging over the lamp variables. See, for example,
Lehner, Neuhauser and Woess \cite{PathLNW} for percolation and
Grabowski and Schick \cite{PathGS} for decomposition methods in
finite-field homology gradients. Our lamp group has order divisible
by the characteristic. Its normalized averaging idempotent is
unavailable. We instead multiply separate equations by nilpotent
elements and decompose the \emph{domain} of the resulting system.

Fix an integer $h\ge1$ (local to the lamp construction) so large that
\begin{equation}\label{path:parameters}
 \delta=p^{-h},\qquad q=1-\delta,\qquad \rho=q^4>19/20.
\end{equation}
Use Lemma~\ref{path:embedding} with $b_0=4h$. Our group and finite
quotients are
\[
 \Delta=D\times\Lambda,\qquad D_j\times\Lambda_j.
\]
The defining matrices will already lie over $D\times W$. We
therefore work on $D_j\times W_j$ by regular restriction. This
avoids using any basis for the action of the second shift $t$.

A point of $W_j$ is a pair $(\eta,l)$ with lamp configuration
$\eta$ and cyclic position $l$ modulo $m=p^j$. Right multiplication
by $s$ advances $l$ by one and leaves $\eta$ fixed. Right
multiplication by $c_i$ adds one unit in the $i$th lamp at site
$l$. At every position use the same basis for functions of $\eta$.
To specify it, let $\tau_{i,l}$ denote the translation operator in
the indicated coordinate and put $z_{i,l}=\tau_{i,l}-1$. As a
module over the translations, the space of functions of $\eta$ is
regular. Applying the group algebra to the delta function at zero
identifies this space with
\[
 \mathbb F_p[z_{i,l}:1\le i\le4h,\ l\in\mathbb Z/m\mathbb Z]
 \big/ (z_{i,l}^p:i,l).
\]
Indeed the displayed relations follow from $\tau_{i,l}^p=1$,
the generators recover all translations, and both dimensions are
$p^{4hm}$. Use the basis of monomials with each exponent in
$\{0,\ldots,p-1\}$.

\begin{lemma}[Selecting equations by a lamp monomial]\label{path:monomial}
Start with a finite system whose coefficients involve only $D$ and
$s$. A row may be repeated any fixed number of times. Multiply
each row on the left by a chosen monomial in the $c_i-1$. On the
finite quotient the kernel dimension is the sum over the basis
monomials of the kernel dimensions of the following systems.
For a basis monomial with exponents $\alpha_{i,l}$, keep the row
with multiplier $\prod_i(c_i-1)^{e_i}$ at position $l$ exactly when
\[
 \alpha_{i,l}+e_i<p\quad\text{for every }i.
\]
The retained equation acts on the coefficient of that basis
monomial without its multiplier.
\end{lemma}

\begin{proof}
Before multiplication the row at $l$ combines coefficients of the
same basis monomial, even if the row uses the shift, since the
basis is independent of the position. The left multiplier at $l$
adds the exponent vector $(e_i)_i$ at that site to a basis
monomial or kills it. The addition is injective on the surviving
vectors. Thus in that output row and position no two surviving
input monomials interfere. Equations in different rows or at
different positions have separate targets. Taking all the kernel
conditions gives the direct sum asserted.
\end{proof}

After division by the number of lamp configurations the sum becomes
an expectation over independent uniform exponents. Divide the $4h$
generators into four blocks of $h$ each.
\begin{itemize}
\item For each equation on an edge from $l$ to $l+1$ take $h$
copies, multiplying them individually by $c_i-1$ for indices in
the first block. The edge equations hold if at least one copy
survives. The only exception is when all $h$ exponents are $p-1$.
Thus the edge is active with probability $q$.
\item For a vertex equation of type I, II or III use the
corresponding one of the three remaining blocks. Multiply that
row by the product of $(c_i-1)^{p-1}$ over the block. The equations
of this type hold when all the corresponding exponents are zero.
We call this a mark of the given type, of probability $\delta$.
\end{itemize}
The four events at a site are independent, and sites are independent.
All equations of one type at the same site use the same event. Marks
of different types can coincide. This prescription uses finitely
many group-ring rows independently of $m$.

\section{The path equations and their rational contribution}
\label{path:equations}

We now specify the ungated rows to which Lemma~\ref{path:monomial}
will be applied. Every edge equation is a transport by an
invertible operator. For example the constraint
$Y(l+1)=t_1^{-1}Y(l)$ comes from the row $(s-t_1^{-1})Y=0$.
Rows at marks will use only group elements of $D$ and scalar
coefficients. The cyclic position $l$ is used to describe the
regular evaluation of the rows. It is never a parameter in the
entries of the matrix.

\subsection{Separating the two factors in the equations}

Fix a color $k\ge1$. We will retain the contribution of $B_{a,b}$
only if
\[
  \kappa(a)=1+v_p((p+1)a-1)=k .
\]
The coefficient $p+1$ keeps the argument of the valuation nonzero
for every integer $a$, and it is a unit modulo every power of $p$.
Let $m_k=p^k$. In $\mathbb F_p^{m_k}$ take the cyclic shift $R_k$
sending $e_i$ to $e_{i+1}$, with indices modulo $m_k$.
Let $E_k$ be the coordinate subspace spanned by the $e_i$ for
which $(p+1)i-1$ is divisible by $p^{k-1}$ but not by $p^k$.
In particular
\[
 R_k^a e_0\in E_k\quad\Longleftrightarrow\quad \kappa(a)=k .
\]
This auxiliary cyclic shift is fixed once the matrix is specified.
The cycle of positions of length $p^j$ still grows with the quotient.

Write $T=T(a,b)$. Using intermediate variables, the equations
for $B_{a,b}$ can be written in the form
\begin{equation}\label{path:expanded}
 FX=0,\qquad X_{\beta(o)}=Tv_oT^{-1}X_{\alpha(o)}
 \quad(o\in\mathcal O).
\end{equation}
Here $X$ is a list of $n$ variables, $F$ is over $\mathbb F_p[U]$,
and $\mathcal O$ is a list of occurrences with $v_o\in V$. Apart
from $T$, all the data are independent of $a,b$. Indeed, choose
expressions for the finitely many group elements in $B$ as words
in $U,V$. Evaluate the words on their inputs from right to left,
assigning a fresh variable to every step. The steps involving $U$
and the final linear combinations form $F$. The other steps give
the occurrences. For each variable add a further occurrence
$\alpha(o)=\beta(o)$ at that variable and $v_o=1$. These equations
are identities in \eqref{path:expanded}. They ensure that every
variable appears in the list of pairs. The resulting solution
space projects bijectively to the original kernel, because the
intermediate variables in the evaluation have unique values.

\subsection{Transport and marks}

At every position the unknowns are as follows. One scalar slot
stands for a vector in the regular module
$V_j=\mathbb F_p^{D_j}$ after the lamp decomposition.
\[
\begin{array}{c|c|c}
 \text{list}&\text{number of scalar slots}&
          \text{transport to the next position}\\ \hline
 X& n&1\\
 Z&|\mathcal O|&1\\
 Y_1&2|\mathcal O|&t_1^{-1}\\
 Y_2&2|\mathcal O|&t_2^{-1}\\
 W'&m_k n&t_1^{-1}R_k
\end{array}
\]
The last transport acts on the regular and coordinate factors
separately. Denote the sum of the middle column by $c_k$.
On every active edge apply these transports. The equations at a
vertex with the specified mark are
\begin{align*}
 \mathrm{I}:\quad &FX=0,\quad
 Y_{1,o}=(X_{\alpha(o)},X_{\beta(o)}),\quad
 W'_\alpha=e_0\otimes X_\alpha,\\
 \mathrm{II}:\quad &Y_{1,o}=Y_{2,o},\quad
 W'_\alpha\in E_k\otimes V_j,\\
 \mathrm{III}:\quad &Y_{2,o}=(Z_o,v_o Z_o).
\end{align*}
The indices range over all occurrences and all $X$ variables as
appropriate. The membership condition at II consists of equations setting to zero the entries
on the coordinates outside $E_k$. These prescriptions and the
lamp multipliers define a single finite matrix, denoted $\mathcal{P}_k$,
over the group algebra of $\Delta$.

Delete the inactive edges of the oriented cycle. Whenever there
is at least one deleted edge, each resulting component is a path,
possibly a single vertex. Number its vertices from zero in the
direction of the active edges. Distinct paths have disjoint unknowns
and no equations between them. On each path the edge equations
identify all the unknowns with their values at the first vertex,
so its solution dimension is at most $c_k |D_j|$ independently
of its length.

\begin{lemma}\label{path:once}
Suppose a path has exactly one mark of each type at positions
$u,v,w$ respectively. Put $a=v-u$, $b=w-v$. Its contribution
to the kernel dimension divided by $|D_j|$ is
\[
 \begin{cases}
   \nu_{D_j}(B_{a,b})&\kappa(a)=k,\\
   0&\kappa(a)\ne k .
 \end{cases}
\]
\end{lemma}

\begin{proof}
Use $X$ as a constant along the path. The type I equations fix
the first pairs at $u$. At $v$ the second pairs are thus
$t_1^{-a}(X_{\alpha(o)},X_{\beta(o)})$. At $w$ they are
\[
 t_2^{-b}t_1^{-a}(X_{\alpha(o)},X_{\beta(o)})
 = T^{-1}(X_{\alpha(o)},X_{\beta(o)}).
\]
The type III equations first determine $Z_o$ and then give exactly
the second equations in \eqref{path:expanded}. At $v$ the value
of $W'_\alpha$ is $R_k^a e_0\otimes t_1^{-a}X_\alpha$, so type II
imposes either no further constraint or $X=0$. Every other value
is uniquely determined by the transports. They are invertible,
so no order of the three marks is required.
\end{proof}

For example marks at $u=4$, $v=1$, $w=3$ use the translation
$t_1^{-3}t_2^2$. The system is first read backwards for three
steps and then forwards for two. If $u=v=w$ the three sets of
equations simply hold at the same vertex and $T=1$. Both
possibilities must be included when counting the contributions.

\subsection{Repeated and missing marks}

The following count controls the contribution of every remaining
path. In particular it isolates the dependence on the variable
group quotients in Lemma~\ref{path:once}.

\begin{lemma}\label{path:other}
For fixed $k$ and a fixed path with specified marks, other than a
path with precisely one of each type, the solution dimension divided
by $|D_j|$ has a nonnegative rational limit independent of all the
bits. The limit depends only on the following finite record:
\begin{enumerate}
 \item each of the three mark counts capped at two,
 \item the residue of the type I position modulo $m_k$ if unique,
 \item the set of residues of type II positions modulo $m_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
If possible values of a list of variables at one position lie in
a space of dimension $o(|D_j|)$, imposing zero on that list costs
$o(|D_j|)$ in solution dimension. This follows by applying
rank-nullity to projection from the original solution space. For a
bounded number of lists we may sum the bounds. Since transports are
invertible, zero at one site forces zero along the whole path for
the same list.

For a group element of order $r$ in $D_j$ the fixed vectors in
$V_j$ have dimension $|D_j|/r$, by the orbit decomposition of a
regular permutation. Each of the following arguments uses a fixed
pair of marks of a repeated type at distance $d>0$. The group
elements whose fixed spaces are used have orders tending to infinity
by the properties following \eqref{path:pairlimit}.

\begin{itemize}
\item At two marks of type I the same $X$ appears at both ends of
each comparison. Since every variable occurs, all $X_\alpha$ are
fixed by $t_1^d$. We may set $X$ to zero at negligible cost.
Then $Y_1$ and $W'$ vanish.
\item At two marks of type II the common value of the two lists
at the first of them is transported by both $t_1^{-d}$ and
$t_2^{-d}$ to the common value at the second. Every component
therefore lies in the fixed space of $t_2^d t_1^{-d}$. We may
set both $Y_1$ and $Y_2$ to zero.
\item At two marks of type III the first component of each pair
equals the same $Z_o$. Thus $Z_o$ is fixed by $t_2^d$. Setting
all $Z_o$ to zero forces $Y_2$ to vanish by the second components
as well. No commutation between $v_o$ and the transport is needed.
\end{itemize}

For the four lists other than $W'$ consider a line of vertices
with an edge present when the corresponding type appears:
\[
 X\ \mathop{-}^{\mathrm I}\ Y_1\
 \mathop{-}^{\mathrm {II}}\ Y_2\
 \mathop{-}^{\mathrm {III}}\ Z .
\]
Zero propagates in both directions across any present edge. For
type I this uses the extra occurrences, and for type III it uses
the first components. Hence each component containing a repeated
type has zero values throughout after the preceding reductions.
In particular, if all three types occur and one repeats, the
four lists vanish and type I also sets $W'=0$.

For a surviving component all its edges occur only once. No such
component contains both $X$ and $Z$ in the cases of this lemma.
We list its possible dimensions before taking account of the
residue constraints.
\begin{itemize}
\item If it contains $X$ and there is no type I, the free list
$X$ contributes $n$ after normalization. If type I occurs, the
admissible $X$ are exactly $\ker F$. Once chosen, $X$ fixes $Y_1$
and, if connected, $Y_2$, since the transports can be followed in
either direction. For sufficiently large $j$ the normalized
dimension is
\[
 \frac{\dim\ker F(U)}{|U|}
\]
by regular restriction. This is where the coefficients of $F$
being confined to the finite factor $U$ matter.
\item If it contains $Z$, the free values $Z_o$ determine every
list there by the type III equations followed, when present, by
the type II equations. The contribution is $|\mathcal O|$.
\item Any other component consists of one or both pair lists.
Choose one pair per occurrence freely. The contribution is
$2|\mathcal O|$ for that component.
\end{itemize}

If type I occurs exactly once, $W'$ is fixed by $X$ and imposes
$X=0$ if some type II position minus the type I position has
the wrong residue. This removes the entire contribution of the
component containing $X$ in that case. When type I repeats, the
list $W'$ has already been set to zero. When type I is absent
there is no coupling of $W'$ with the other lists. If $J$ is the
set of type II residues, the extra contribution is
\[
 n\dim_{\mathbb F_p}\bigcap_{v\in J}R_k^{-v}E_k,
\]
with the full coordinate space for an empty intersection. The
regular translations in the transport of $W'$ preserve each
coordinate restriction. These counts apply also if a repeated
type II has eliminated both pair lists. They exhaust the remaining
equations and give the stated finite dependence.
\end{proof}

\subsection{A convergent sum over paths}

For a path of length $L$ in vertices let $\xi$ specify all the marks
on it. Denote by $d_j(L,\xi)$ its solution dimension divided by
$|D_j|$, and let $\mathbb E_L$ average over the three independent
mark processes on those $L$ vertices. In particular,
$0\le d_j(L,\xi)\le c_k$. At a fixed vertex of a cycle of length
$m=p^j$ the probability that a path of $L<m$ vertices starts
there is
\[
 \delta^2 q^{L-1}.
\]
The two boundary edges are distinct, and the $L-1$ internal edges
must all be present. A path is counted just once, at its start.
By Lemma~\ref{path:monomial} and the normalization by cycle
length, summing over starts gives
\begin{equation}\label{path:average}
 \nu_{D_j\times\Lambda_j}(\mathcal{P}_k)
   =\sum_{L=1}^{m-1}\delta^2 q^{L-1}
      \mathbb E_L d_j(L,\xi)+e_j,
 \qquad
 0\le e_j\le c_k(q^m+m\delta q^{m-1}).
\end{equation}
The error deals with the cycle having zero or one inactive edge.
For it the dimension is bounded even by the full ambient dimension
$c_k m|D_j|$, which suffices after division by $m|D_j|$.
There is no factor of $L$ in the displayed sum. We count the
dimension on a whole path at the start of that path.

For any truncation at $L_0$, the tail of the sum excluding $e_j$
is bounded by $c_k\delta q^{L_0}$. For each fixed length and mark
pattern the preceding lemmas give a limit. We can therefore first
take the limit over $j$ for bounded lengths, then let $L_0$ tend
to infinity. In particular the negligible dimensions in the proof
of Lemma~\ref{path:other} need only be negligible for each fixed
pattern separately.

\begin{proposition}\label{path:formula}
There is a rational $B_k\ge0$, independent of the partition and
bits, such that
\[
 \lim_j\nu_{D_j\times\Lambda_j}(\mathcal{P}_k)
 = B_k + A\sum_{\substack{(a,b)\in\mathbb Z^2\\\kappa(a)=k}}
         c\,\rho^{d(a,b)}\epsilon_{i(a,b)},
\]
where $i(a,b)$ is the index of the class containing $(a,b)$, and
\[
 d(a,b)=\max\{|a|,|b|,|a+b|\},\qquad
 c=\frac{\delta^5}{(1-\rho)^2}.
\]
\end{proposition}

\begin{proof}
Assign value zero to a record with one mark of each type and the
rational value of Lemma~\ref{path:other} to all other terminal
records. Add to the record the residue of the next site to read.
Starting at residue zero, the record evolves by a finite transition
matrix $P$ with rational entries. Indeed each step reads three
independent Bernoulli marks with rational probabilities. The counts
are increased up to two, the position of type I is stored precisely
while that count is one, the type II residues are accumulated by
union, and the next position advances by one. The states can be
restricted to the reachable records. If $u$ is the initial row
distribution and $g$ the column of terminal values, the part of
\eqref{path:average} corresponding to these values has limit
\[
 B_k=\sum_{L\ge1}\delta^2 q^{L-1}uP^Lg
     =\delta^2 uP(I-qP)^{-1}g .
\]
The inverse exists because $P$ is stochastic and $0<q<1$.
Rationality follows by inversion over $\mathbb Q$. This calculation
matters because a sum of rational path contributions without the
finite record need not be rational.

For the remaining paths fix $a,b$. The positions $0,a,a+b$ have
span $d(a,b)$, since the three absolute differences give precisely
the maximum in its definition. Exactly $\max(0,L-d(a,b))$ translates
fit in the $L$ sites. Each placement has probability
$\delta^3 q^{3(L-1)}$, including coincident positions, because
each of the three independent types is required exactly once.
Multiplying by the path-start probability and summing gives
\[
 \sum_{L>d(a,b)}\delta^5 (L-d(a,b))\rho^{L-1}
 =\frac{\delta^5 \rho^{d(a,b)}}{(1-\rho)^2}.
\]
Apply Lemma~\ref{path:once} and \eqref{path:pairlimit}. All the
terms being collected are nonnegative and the sum is finite by
the path bound. This proves the formula.
\end{proof}

\section{Allocating independent limits to one residual chain}
\label{path:allocation}

The limiting formula has a discrete input and real output. The
difficulty is that one bit belongs to an entire congruence class.
We choose the moduli so that a class has mass comparable to that
of its first point, while enough new classes continue to appear
at every larger span. This ensures that omitting one class leaves
sufficient freedom in the tail.

\subsection{A partition of all signed offsets}

Order the pairs in $\mathbb Z^2$ by increasing $d(a,b)$, breaking
ties lexicographically. When the first uncovered pair $(a_i,b_i^{\ast})$
is reached, put
\[
 d_i=d(a_i,b_i^{\ast}),\qquad k_i=\kappa(a_i),\qquad s_i=p^{k_i-1}.
\]
Choose a power $P_i$ of $p$, strictly increasing with $i\ge1$,
large enough that
\begin{align}
 P_i&>2^{i+10}(1+d_i+s_i),\label{path:large}\\
 \sum_{n\ge P_i-d_i}(2n+1)^2\rho^n
 &\le \rho^{d_i}.\label{path:smalltail}
\end{align}
This is possible because the series converges. Assign the whole
congruence class $C_i$ of the pair modulo $P_i$ in both coordinates.
Each previous modulus divides $P_i$, so no earlier class meets the
new one. Every pair is covered when its turn has been reached,
since each bounded span has only finitely many points. Moreover
$P_i$ is divisible by $p^{k_i}$ and hence every point of $C_i$
has the same color. Define its weight by
\[
 w_i=\sum_{(a,b)\in C_i} c\rho^{d(a,b)} .
\]
A point distinct from the representative must change at least one
coordinate by a nonzero multiple of $P_i$. Its span is at least
$P_i-d_i$. Since at most $(2n+1)^2$ points have span $n$,
\eqref{path:smalltail} gives
\begin{equation}\label{path:weight}
 c\rho^{d_i}\le w_i\le2c\rho^{d_i}.
\end{equation}
The same count shows $\sum_i w_i<\infty$.

\begin{lemma}\label{path:abundance}
For $k\ge1$ put $s_0=p^{k-1}$. At each span $n\ge16s_0$ there
are at least $n/(8s_0)$ representatives of color $k$.
\end{lemma}

\begin{proof}
Restrict to the positive pairs $a+b=n$ with $1\le a\le n-1$.
The color condition selects a residue class modulo $s_0$ and
removes one of its classes modulo $ps_0$. Their difference in
counts is at least
\[
 (n-1)(1-1/p)/s_0-2\ge n/(4s_0).
\]
If such a pair is not a representative, it belongs to a class of
the same color whose representative has span at most $n$. The
two pairs differ in some coordinate by at least $P_i$, forcing
$P_i\le2n$. That class contains at most $1+n/P_i\le3n/P_i$
positive pairs on the diagonal. Counting even the representative
itself in this upper bound is harmless. The number of lost
candidates is at most
\[
 3n\sum_{i:k_i=k} \frac{1}{P_i}
 \le \frac{3n}{s_0}\sum_{i\ge1}2^{-i-10}
 <\frac{n}{8s_0}
\]
by \eqref{path:large}. This proves the lower bound, including
possible interference from representatives with a nonpositive
coordinate.
\end{proof}

\subsection{Subsets of the classes}

We record a version of the interval criterion for subsums that
also handles several target masses. For the classical two-part
condition and its variants see Marchwicki and Miska
\cite{PathKakeya}.

\begin{lemma}\label{path:bins}
Suppose $(u_i)_{i\ge1}$ is a summable sequence of positive numbers
and $b\ge2$ is an integer. If for every $i$ one has
\[
 \sum_{j>i}u_j\ge (b-1)u_i,
\]
then any $b$ nonnegative numbers with sum $\sum_i u_i$ are the
sums on the parts of some partition of the indices into $b$
labeled parts, allowing empty parts.
\end{lemma}

\begin{proof}
At step $i$ the sum of the unfilled targets is at least $bu_i$,
so one of them is at least $u_i$. Assign $i$ to such a target
and subtract its weight. The remainders are nonnegative, and
their sum tends to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{path:translated}]
For color $k$ retain just the representatives of span at least
$n_k=16p^{k-1}$. Give the omitted classes bit zero. Write $I_k$
for the retained index set and $W_k=\sum_{i\in I_k}w_i$.
By Lemma~\ref{path:abundance},
\[
 W_k\ge c\rho^{n_k}.
\]
For any $i\in I_k$ the later terms in $I_k$ include at least one
representative at every strictly larger span. Therefore
\[
 \sum_{\substack{l\in I_k\\l>i}} w_l
 \ge c\rho^{d_i}\frac{\rho}{1-\rho}
 \ge w_i
\]
by \eqref{path:parameters} and \eqref{path:weight}. By the two-part
case of Lemma~\ref{path:bins}, all values of $[0,W_k]$ are sums of
subsets of these weights. The weights need not be sorted within
a span.

Take
\[
 r_k=\left\lceil\frac{1}{c\rho^{n_k}}\right\rceil,
 \qquad M_k=\mathcal{P}_k^{\oplus r_k},\qquad b_k=r_k B_k ,
\]
where $\mathcal{P}_k$ in this direct sum denotes the path matrix of
Section~\ref{path:equations}. For a desired $x_k\in[0,1]$ the
value $x_k/(r_k A)$ is at most $W_k$. Choose bit one on a subset
of $I_k$ with exactly this sum and bit zero on its complement.
Each choice uses a disjoint set of indices. Together they give
one assignment on all classes, hence one chain of quotients of
$D$. Take the product with the lamp chain of
Lemma~\ref{path:embedding}. Proposition~\ref{path:formula} gives
the stated limit for each $k$. The product chain is residual
since each factor chain is residual, and $\Delta$ is finitely
presented by the free and direct product presentations.
\end{proof}

\subsection{Synchronized intersections}

For one matrix the subset allocation already gives an interval.
We include a refinement in which intersections of several towers
encode the full joint law of a finite list of events. The number
of events can grow from one matrix to the next.

\begin{corollary}\label{path:joint}
Fix any sequence of positive integers $r(k)$. On the same $\Delta$
there are finite matrices $M_k'$ and nonnegative rational $b_k'$
with the following property. Given independently probability laws
$\mu_k$ on $\{0,1\}^{r(k)}$, there are normal residual $p$-chains
$(N_{r,j})_j$ for $r\ge1$ such that for every $k$ and every
nonempty $S\subseteq\{1,\ldots,r(k)\}$,
\[
 \lim_j \nu_{\Delta/\bigcap_{r\in S}N_{r,j}}(M_k')
 = b_k'+\mu_k\{\omega:\omega_r=1\text{ for all }r\in S\}.
\]
\end{corollary}

\begin{proof}
Use the synchronized choices of Corollary~\ref{pair:sync} for the
classes $C_i$. Each tower uses the same lamp chain. At a common
level the intersection imposes the union of the tests for zero
bits, so its limiting bit in class $i$ is the minimum of the
selected bits. The rational term is independent of these choices.

Replace the starting span by $n_k'=32p^{k-1}2^{r(k)}$, and let
$I_k',W_k',r_k'$ be the corresponding retained indices, total weight
and block count. Use $M_k'=\mathcal{P}_k^{\oplus r_k'}$ with the path matrix
as before, and $b_k'=r_k'B_k$. At every larger span there are at
least $2^{r(k)}$ retained representatives by Lemma~\ref{path:abundance}.
Thus the tail after a retained $i$ of color $k$ is at least
\[
 2^{r(k)} c\rho^{d_i}\frac{\rho}{1-\rho}
 \ \ge\ (2^{r(k)}-1)w_i .
\]
For each $\omega\in\{0,1\}^{r(k)}$ give its part target weight
$\mu_k(\omega)/(r_k'A)$. Add the unused mass
$W_k'-1/(r_k'A)\ge0$ to the all-zero part. Allocate the weights by
Lemma~\ref{path:bins}. For an index assigned to $\omega$ use bit
$\omega_r$ in tower $r$ for $r\le r(k)$ and zero thereafter.
Set the unused indices to zero in all towers. The minimum over a
nonempty $S$ is one exactly for parts where all the named
coordinates are one. In particular the additional mass in the
all-zero part never contributes. Proposition~\ref{path:formula}
now proves the claim.
\end{proof}

The joint measurements use the same stage number in the different
chains. Inserting intermediate subgroups in a single chain preserves
its individual limits by monotonicity. Doing so independently in
several chains need not preserve the levelwise intersections used in
the proof.

\section{Generic rows in a residual tower}\label{rank:section}

The previous construction carries a rational contribution from paths missing
one or more of the required marks. To prescribe a zero limit, we would like
to impose enough independent equations to consume exactly that contribution.
The equations must come from fixed group-ring elements. In particular we
cannot choose coefficients separately for the different quotients, or even
for different positions of a single quotient.

We first give a rank extension theorem which applies to any input tower.
Each new entry is a single group element. The independence comes from its
conjugates in a suitable finite quotient. Two issues require some care.
Over the prime field there need not be a specialization giving all desired
ranks. Also, a quotient giving a good approximation for one matrix might
have a large kernel on words outside that matrix. We handle the first issue
by cyclic translations and the second by refinement.

Throughout this section let $\Delta$ be a finitely generated group with
a descending residual chain $\mathcal N=(N_j)$ of normal subgroups of
$p$-power index. For a matrix $M$ over $\mathbb F_p[\Delta]$ with $b$
columns, use the notation
\[
 r_{\mathcal N}(M)=
 \lim_j\frac{\operatorname{rank} M(\Delta/N_j)}{[\Delta:N_j]},
 \qquad v_{\mathcal N}(M)=b-r_{\mathcal N}(M).
\]
These limits exist by Lemma~\ref{pair:mono}. We use the action
$(g f)(x)=f(xg)$ on functions on a finite group, extended linearly.
Recall also that on restriction to any subgroup the regular module is a
direct sum of regular copies. In particular, if the coefficients of $M$
lie in that subgroup, normalized rank in the ambient group equals normalized
rank in the subgroup. Both the numerator and the denominator acquire the
same factor.

\begin{theorem}[Simultaneous generic rows]\label{rank:transfer}
Let $s,t$ be free generators of $F_2$. There is a rule sending
$\mathcal N$ to a residual normal $p$-chain $\widehat{\mathcal N}$ in
$\Delta*F_2$, with
\[
 \widehat N_j\cap\Delta=N_j.
\]
The rule preserves levelwise inclusions of input chains. Write $r,v$ for
limiting normalized rank and nullity in the respective chains. Take any
finite matrix $M$ over $\mathbb F_p[\Delta]$ and any positive integer $a$.
Use $Y$ of the appropriate shape in each of the following formulas, with
entries $s^it s^{-i}$ for pairwise distinct nonnegative integers $i$.
Then
\begin{align}
 v\left(\begin{bmatrix}M\\ Y\end{bmatrix}\right)
   &=\max\{v(M)-a,0\}
       &&\text{if $Y$ has $a$ rows},\label{rank:stack}\\
 r(YM)&=\min\{a,r(M)\}
       &&\text{if $Y$ has $a$ rows},\label{rank:left}\\
 r(MY)&=\min\{a,r(M)\}
       &&\text{if $Y$ has $a$ columns}.\label{rank:right}
\end{align}
The identities hold simultaneously and remain valid if any of the chosen
entries are inverted.
\end{theorem}

We will use the theorem with two and sometimes four extra free generators.
The number of elements in the list can grow without bound even for a
single use of the theorem on a countable collection of matrices.
The procedure preserves finite presentability of the ambient group.

There is a distinction between the approximation used here and rank
approximation in a prescribed completion. For example, Jaikin-Zapirain and
Souza \cite{RankJS} identify the inner rank over completed group algebras
of finitely generated torsion-free pro-$p$ groups with an open free-by-$\mathbb
Z_p$ pro-$p$ subgroup by approximation on finite quotients. Our input
includes a chain and can contain torsion. The conclusion constructs a chain
on an enlarged group. It makes no identification with inner rank.

\subsection{Independence at the positions of a finite quotient}

Let $Q$ be a finite group, $q=|Q|$, and let $V$ be a subspace of
$(\mathbb F_p^b)^Q$ invariant under left translations. Write $D=\dim V$
and denote evaluation of the $i$-th coordinate at $x$ by
$\lambda_{x,i}\in V^*$. Put
\[
 U_x=\operatorname{span}\{\lambda_{x,1},\ldots,\lambda_{x,b}\}.
\]
In the main applications $V$ is either the kernel or the image of a matrix
of right translations. Invariance then follows by commutation with left
translations.

\begin{lemma}\label{rank:balance}
For every $S\subseteq Q$ one has
\[
 \dim\sum_{x\in S} U_x\ \ge\ \frac{|S|D}{q}.
\]
\end{lemma}

\begin{proof}
The entire list of evaluations spans $V^*$ since their common kernel in
$V$ is zero. Choose a basis from the list and translate that basis by a
uniformly distributed group element. The translate is again a basis. Each
of its $D$ positions, counted with multiplicity, is individually uniform
on $Q$. The expected number landing in $S$ is $|S|D/q$, and for every
translate these functionals are independent in the sum on the left.
\end{proof}

Introduce algebraically independent variables $T_{x,\alpha,i}$, one for
each $x\in Q$, $1\le\alpha\le a$, $1\le i\le b$. Consider the $aq$
linear functionals
\[
 \phi_{x,\alpha}=\sum_{i=1}^b T_{x,\alpha,i}\lambda_{x,i}.
\]

\begin{lemma}\label{rank:rado}
Over the rational function field in these variables the rank of the
functionals is $\min(D,aq)$.
\end{lemma}

\begin{proof}
We recall the vector-space case of Rado's independent transversal theorem
\cite{RankRado}. A list of subspaces admits independent representatives
if every sublist spans dimension at least its length. Necessity follows
by counting representatives. For sufficiency argue by induction, starting
with a singleton. If a nonempty proper sublist spans dimension equal to
its length, choose representatives there by induction. In the quotient
by their span the remaining sublists satisfy the required inequality by
applying it to their unions with the chosen sublist. Choose representatives
in the quotient and lift them. If there is no such equality, choose any
nonzero vector of the first space and quotient by its line. The strict
inequality on all nonempty sublists of the remaining spaces absorbs this
loss of one dimension.

Apply the criterion to $a$ copies of each $U_x$. A sublist supported
on the positions in $S$ has at most $a|S|$ terms. When $D\ge aq$,
Lemma~\ref{rank:balance} gives exactly the needed inequality. When
$D<aq$, enlarge the ambient space by a direct summand of dimension
$aq-D$, adding this \emph{same} summand to every subspace. Every nonempty
sublist now spans dimension at least
\[
 D|S|/q+aq-D=a|S|+(aq-D)(1-|S|/q).
\]
Choose independent representatives and project back. Their projections
span at least $aq-(aq-D)=D$ dimensions. In either case we have exhibited a
choice from the original spaces of the desired rank. Expressing it in
the given spanning lists shows that some minor of this size is a nonzero
polynomial, which proves the assertion.
\end{proof}

Translations are essential in Lemma~\ref{rank:balance}. For a subspace
supported on one position the restriction to $a$ rows at that position
could cost almost all the rank. In our setting the averaging argument
gives the necessary inequality even on small subsets of positions.

\subsection{Realization by a finite group extension}

Assume now that $Q$ is a finite $p$-group. We first allow one free
generator per entry of $Y$. There are $ab$ such generators, versus $qab$
variables in Lemma~\ref{rank:rado}. We need the latter number of
independent translations. Let $P=p^h$ and set
\[
 E=\bigoplus_{x,\alpha,i} C_P e_{x,\alpha,i},\qquad W=E\rtimes Q,
\]
where each $e_{x,\alpha,i}$ denotes the indicated cyclic generator and
$Q$ translates the first index on the left. Map the free letter
$g_{\alpha,i}$ to $e_{1,\alpha,i}$ and retain the copy of $Q$. The
conjugates of the letters generate the whole base, hence this is a quotient
of $Q*F_{ab}$. With the convention that group elements are written $(e,x)$,
\[
 (e,x)(0,y)=(e,xy),\qquad
 (e,x)(e_{1,\alpha,i},1)=(e+e_{x,\alpha,i},x).
\]
Thus right translation by a single letter acts at the different positions
by the distinct cyclic shifts we require.

Identify the functions on $E$ with its regular module
$\mathbb F_p[E]$, using the basis indexed by negatives of the group
elements so that a positive shift acts as multiplication by the positive
generator. On the space $V\otimes\mathbb F_p[E]$ the map defined by the
letters now has the matrix of Lemma~\ref{rank:rado}, with the indeterminates
replaced by the cyclic generators. Using inverse letters simply replaces
some members of a cyclic basis by their inverses.

\begin{lemma}\label{rank:box}
For fixed $Q,V,a,b$ the rank over $\mathbb F_p$ of this last map, divided
by $|E|$, tends to $\min(D,aq)$ as $h\to\infty$.
\end{lemma}

\begin{proof}
Write $m=\min(D,aq)$ and assume $m>0$. Choose a nonzero $m$-rowed minor
with determinant $f$ in the polynomial ring in $l=qab$ variables. In this
argument the group algebra of the base is commutative. The monomials
with each exponent in $\{0,\ldots,P-1\}$ give a basis after substitution.
If the degree of $f$ in each variable is at most $d$ and $P>d$, then
multiplication by $f$ has rank at least $(P-d)^l$. Indeed, restrict its
domain to the monomials with exponents below $P-d$. Their products with
$f$ involve no reductions of exponents. These products are independent
by injectivity of multiplication by the original nonzero polynomial.

Compose the chosen square submatrix with its adjugate. The result acts
by $f$ in each of $m$ components. The full map therefore has rank at least
$m(P-d)^l$ and at most $mP^l$. Division by $P^l$ proves the claim.
\end{proof}

In particular no semisimplicity assumption is hidden in the realization.
The specialized determinant need not be a unit. Even a nilpotent such
as a cyclic generator minus the identity can have normalized rank close
to one. Also the order of limits matters. The number of variables in
Lemma~\ref{rank:box} depends on $Q$, and we use the lemma at a fixed
quotient before passing further down the input chain.

For stacking take $V=\ker M(Q)$. The $Q$-entries act on functions on
$W$ separately at each base point $e$. Consequently
$\ker M(W)=V\otimes\mathbb F_p[E]$. On this kernel the loss of dimension
from imposing the new rows equals the rank in Lemma~\ref{rank:box}. With
$r_Q,v_Q$ denoting normalized ranks and nullities at $Q$, we obtain
\[
 \lim_{h\to\infty} r_W\left(\begin{bmatrix} M\\Y\end{bmatrix}\right)
   =r_Q(M)+\min(a,v_Q(M)).
\]
For the left product use $V=\operatorname{im} M(Q)$ instead. This gives
\[
 \lim_{h\to\infty} r_W(YM)=\min(a,r_Q(M)).
\]
The transposed operator of a matrix on a regular representation is
obtained by transposing indices and replacing every group label by its
inverse. Apply the left product argument to the resulting matrices for
$M$ and $Y$ in reverse order to obtain the same limit for the right
product. This explains why inverse letters were included.

\subsection{Compressing the list of free generators}

The substitution by two letters must allow arbitrarily large lists
\emph{in the same tower}. Merely observing that $F_2$ has free subgroups
of every finite rank would leave a question about extending the finite
quotients of those subgroups.

\begin{lemma}\label{rank:extend}
Let $I$ be a finite set of distinct nonnegative integers and $Q$ a finite
$p$-group. Consider an assignment of the elements $s^it s^{-i}$, $i\in I$,
to elements of a finite $p$-group $W$ containing $Q$, such that the assigned
elements together with $Q$ generate $W$. There is a finite $p$-quotient
$P'$ of $Q*F_2$ embedding $Q$ such that the subgroup of $P'$ generated by
$Q$ and the indicated elements maps onto $W$ by the assignment, identically
on $Q$.
\end{lemma}

\begin{proof}
Choose a power $L$ of $p$ greater than all indices in $I$. In $Q*F_2$
let $K$ be the kernel of the map to $C_L$ sending $s$ to a generator
and killing $Q,t$. Rewriting a presentation using the representatives
$1,s,\ldots,s^{L-1}$ gives a free product of
\[
 s^iQs^{-i}\ (0\le i<L),\qquad
 \langle s^it s^{-i}\rangle\ (0\le i<L),\qquad \langle s^L\rangle .
\]
Indeed the edges for $s$ between consecutive representatives give the
identity in the rewriting except for the wrap to the first representative,
and the original relations are exactly those within the copies of $Q$.
The cyclic factors on the right are infinite.

Use the given assignment, the identity on the first copy of $Q$, and
trivial maps on the remaining factors to map $K$ onto $W$. The kernel
has at most $L$ conjugates under $Q*F_2$, all normal in $K$ and of
$p$-power index there. Their intersection $J$ has $p$-power index in
$K$ since the corresponding quotient embeds in a product of $p$-groups.
The quotient $P'=(Q*F_2)/J$ now does the job. Indeed $J$ lies in the
kernel of the chosen map, so $Q$ embeds and the assignment descends to
the specified subgroup.
\end{proof}

By regular restriction and Lemma~\ref{pair:mono}, for matrices in the
original elements of $Q$ and the chosen letters, normalized rank on $P'$
is at least the corresponding normalized rank on $W$. This is the
direction used to retain the bounds obtained from the determinants.

\subsection{One chain for all matrices}

\begin{proof}[Proof of Theorem~\ref{rank:transfer}]
Write $Q_j=\Delta/N_j$. In $\Delta*F_2$ intersect the kernel of the
retraction onto $Q_j$ killing $F_2$ with the kernels of all maps
\[
 \Delta*F_2\longrightarrow Q_j*F_2\longrightarrow P',
 \qquad |P'|\le j,\qquad P'\text{ a finite }p\text{-group},
\]
where the first map is canonical. Denote this intersection by
$\widehat N_j$. Finite generation and the size bound give only finitely
many kernels at each stage. The result is normal of $p$-power index
and meets $\Delta$ in exactly $N_j$. Any map tested at a given stage
factors through the free product at every later stage. The retraction
kernels also descend. The same factorization proves preservation of
levelwise inclusions between input chains.

For residuality, a fixed nontrivial reduced word survives in some
$Q_i*F_2$ since the finitely many nonidentity $\Delta$-syllables eventually
survive. The kernel of the retraction $Q_i*F_2\to Q_i$ is free of finite
rank, freely generated by the conjugates of the two free generators
by elements of $Q_i$. This follows by rewriting with transversal $Q_i$.
For clarity, a finite-rank free group is residually $p$ by mapping
the free generators to $1+X_l$ in the units of noncommutative formal
power series over $\mathbb F_p$. In a nonempty reduced word grouped into
maximal powers, the term taking exponent $p^{v_p(e)}$ from each power
of signed exponent $e$ has nonzero coefficient by Frobenius. Its monomial
has as many runs as the word has powers, so no choice omitting a power
can contribute, and the lengths of its runs specify all the chosen
exponents. Truncation beyond its degree yields a finite group of units
with constant coefficient one, of $p$-power order. Intersecting kernels
of maps to finite $p$-groups of bounded size gives characteristic
subgroups of $p$-power index with trivial intersection. Applied in the
free kernel of the retraction, these give finite $p$-quotients of the
full free product separating its elements. Thus some finite test detects
the original word and is included at a sufficiently late stage.

Fix $i$. For every approximation from Lemma~\ref{rank:box} at $Q_i$,
use Lemma~\ref{rank:extend} and take $j$ at least $i$ and at least the size
of the resulting quotient. The level $j$ test includes its map. Hence
the limiting normalized rank dominates every such approximation, by
monotonicity. Letting $h$ tend to infinity at this fixed $i$, we obtain
the three lower bounds
\[
 r_{Q_i}(M)+\min(a,v_{Q_i}(M)),\qquad
 \min(a,r_{Q_i}(M)),\qquad
 \min(a,r_{Q_i}(M))
\]
for the stack and the two products. Let $i$ tend to infinity.
Conversely the normalized rank of $M$ alone in the extended quotient
at level $j$ equals $r_{Q_j}(M)$ by the restriction property. The stack
can increase rank by at most $a$ in normalized units, and never has
rank exceeding its column count. The product cannot exceed either
factor rank. These elementary bounds give exactly the opposite inequalities
in the limit. Subtracting the stack rank from its column count gives
\eqref{rank:stack}. No part of the definition of $\widehat N_j$ used the
chosen matrices.
\end{proof}

\section{Intervals starting at zero and scalar operators}\label{rank:scalars}

\begin{theorem}[Simultaneous intervals]\label{rank:intervals}
For each prime $p$ there is a finitely presented residually $p$ group
$\Gamma$ and a sequence of finite matrices $B_k$ over
$\mathbb F_p[\Gamma]$ such that for every sequence $y_k\in[0,1]$ one
residual normal chain $\mathcal R=(R_j)_{j\ge0}$ satisfies
\[
 [\Gamma:R_j]=p^j,\qquad v_{\mathcal R}(B_k)=y_k
 \quad(k\ge1).
\]
Each interval can be enlarged to a prescribed bounded interval
$[0,L_k]$ by changing the respective matrix before choosing the targets.
\end{theorem}

\begin{proof}
Use Theorem~\ref{path:translated} on its finitely presented group
$\Delta$. Write its rational offsets as $b_k=u_k/d_k$ with nonnegative
integer $u_k$ and positive integer $d_k$. Start with $d_k$ copies of
the matrix realizing $b_k+x_k$. Stack $u_k+d_k-1$ rows from
Theorem~\ref{rank:transfer} below this direct sum. Omit the stacking
when the number of rows is zero. The new limiting nullity on
$\Gamma=\Delta*F_2$ is
\[
 \max\{d_k(b_k+x_k)-(u_k+d_k-1),0\}
 =\max\{d_k x_k-d_k+1,0\}.
\]
Set $x_k=(d_k-1+y_k)/d_k$. All these choices are allowed simultaneously,
and the rows can be chosen without knowing any of the $y_k$.

Include the whole group at the start, omit repeated levels and refine by
successive normal steps of index $p$ as in Lemma~\ref{pair:mono}.
The group is infinite, so every index $p^j$ occurs. Monotonicity
squeezes each inserted normalized nullity between two original values.
All the limits survive. For the last assertion take
$\max(1,\lceil L_k\rceil)$ identical blocks and divide the target by that
number before applying the construction.
\end{proof}

The argument spends only two free generators on the entire sequence.
The denominators $d_k$ affect the sizes of the matrices, and these sizes
need not be bounded. A useful feature of the construction is that the
offset need never be computed from an unknown limiting dimension. The
rational number comes from the finite path states, and the only equation
to solve for the variable part is the displayed affine equation.

\begin{corollary}\label{rank:minone}
Let $M$ be any fixed nonempty rectangular matrix over $\mathbb F_p[\Delta]$.
There is a scalar $u$ over $\mathbb F_p[\Delta*F_4]$, fixed independently
of the input chain, such that each input chain has an extension on which
\[
 r(u)=\min(1,r(M)).
\]
\end{corollary}

\begin{proof}
First multiply on the left by a single row of free letters in a first
extension. Multiply the resulting row on the right by a single column
in a second extension using a fresh free pair. Theorem~\ref{rank:transfer}
applies twice and the second extension preserves ranks of matrices over
the first group. The product is a one-by-one matrix.
\end{proof}

\subsection{The scalar range and its endpoint}

\begin{theorem}\label{rank:scalar}
For each prime $p$ and $0<\varepsilon<1$ there is a finitely presented
residually $p$ group $G$ and a single element $u\in\mathbb F_p[G]$
with no nonzero left or right annihilator such that every
$x\in[0,1-\varepsilon]$ occurs as its normalized nullity limit along a
residual normal chain of indices $p^j$. No nonzero scalar on any group
can have limit one along a residual chain.
\end{theorem}

\begin{proof}
Choose a matrix $B$ from Theorem~\ref{rank:intervals} with $n$ columns
and attainable interval containing $[0,1]$. Fix a power $P$ of $p$
at least $n$. Adjoin an identity block of size $P-n$ to $B$. If the
original nullity limit is $y$, the new rank limit is $P-y$.

Adjoin a finite direct factor $C_P$, retaining the entire factor in
every finite quotient. The new kernels are $R_j\times\{1\}$ for the
former chain $(R_j)$, so the chain stays residual. Multiply every
entry of the enlarged matrix by
\[
 \omega=\sum_{g\in C_P}g .
\]
On the regular representation this sums all coordinates and puts the
result at every position. It has rank one, also when the characteristic
divides the order of the group. The operator of the resulting matrix
on a product quotient is the tensor product with this rank-one operator.
The new rank limit is therefore $(P-y)/P$. Since this is at most one,
Corollary~\ref{rank:minone} realizes it without loss as the rank limit of
a scalar $w$ on a new finitely presented group $G_0$.

For a positive integer $h$ take $G=G_0^h$ and take $u$ to be the product
of the copies of $w$ from the separate factors. On the product of $h$
identical quotients the regular operator is the tensor power of the
original regular operator. Its normalized rank is the $h$-th power of
the normalized rank of $w$. Thus $u$ realizes all limits of the form
\[
 1-(1-y/P)^h,\qquad 0\le y\le1.
\]
Choose $h$ with $(1-1/P)^h\le\varepsilon$. The choice of $G$ and $u$ is
complete before any target has been specified. Finite products preserve
finite presentability and the product chains are residual. The index
refinement of Lemma~\ref{pair:mono} again preserves each limit.

To see the endpoint obstruction, let $w'\ne0$ be any scalar and let
$d$ be its support size upstairs. On every sufficiently deep quotient
in a residual chain its support still has size $d$. The image of its
regular operator is generated by the translates of a vector of that
support size. A basis selected from those translates has supports
covering the entire finite group since the union of supports of the
full orbit does. Thus the rank divided by group order is at least
$1/d$. This is the elementary support inequality for transitive
permutation modules, compare Goldstein, Guralnick and Isaacs
\cite{RankGGI}.

Finally choose a chain giving limit zero for $u$, so $u$ is nonzero.
If $uw'=0$ with $w'\ne0$, the image of $w'$ lies in the kernel of $u$
at every level. The support estimate contradicts zero limiting nullity.
If $w'u=0$ instead, then the rank of $u$ is at most the nullity of $w'$
at every level, contradicting the same estimate. This proves both
annihilator assertions.
\end{proof}

\begin{remark}
The assertion at zero concerns a limit. The element $u$ cannot be a
unit, since its images would then have zero nullity on every quotient.
In fact, in the construction one may take $P>1$, in which case the
norm factor forces zero augmentation. Every finite $p$-quotient then
has the constant functions in the kernel. The existence of these
solutions is compatible with a vanishing normalized limit.
\end{remark}

\begin{corollary}\label{rank:square}
In Theorem~\ref{rank:intervals} one may use square matrices
simultaneously for the entire sequence. The common group may be
taken to be $\Delta*F_4$, where $\Delta$ is the product group
of Theorem~\ref{path:translated}.
\end{corollary}

\begin{proof}
Use the first extension of $\Delta$ in Theorem~\ref{rank:intervals},
including the enlargement to $[0,L_k]$ when desired. Before interpolating
indices, take a second extension of the resulting chain by a fresh free
pair. If $B_k$ has $n_k$ columns, multiply it on the left by $n_k$
generic rows $Y_k$ of the appropriate width. By
\eqref{rank:left},
\[
 r(Y_kB_k)=\min(n_k,r(B_k))=r(B_k).
\]
The number of columns has stayed the same, so each normalized
nullity limit is unchanged. Both extensions preserve the original
quotients on restriction to $\Delta$ at every level. In particular, at
these levels the image of $\Delta$ is still the specified direct product
of the two factor images. Finally interpolate all indices as before.
\end{proof}

\section{Common refinements and the order polytope}\label{rank:joint}

Consider $d$ chains on the same group $G$. For a nonempty set $S$ of
indices, the subgroups
\[
 N_{S,j}=\bigcap_{i\in S} N_{i,j}
\]
give the common refinement at synchronized levels. For a fixed matrix $M$
over $\mathbb F_p[G]$ put
\[
 v_M(S)=\lim_j
 \frac{\dim\ker M(G/N_{S,j})}{[G:N_{S,j}]}.
\]
Each chain in this section is residual and normal of $p$-power index.
We use the actual indices, without requiring different intersections to
have the same index. Write $\mathcal P_d$ for the nonempty subsets of
$\{1,\ldots,d\}$ ordered by inclusion. Call $v:\mathcal P_d\to\mathbb R$
decreasing when $v(S)\ge v(T)$ for $S\subseteq T$.

We also consider observation of the solutions by a fixed group-ring
matrix $J$ with the same number of columns as $M$. Denote by $v_{M,J}$
the profile obtained by replacing the numerator by the dimension of
$J(\ker M)$ on the finite quotient. This limit always exists, since
\begin{equation}\label{rank:observed}
 v_{M,J}(S)=v_M(S)-v_{\left[\begin{smallmatrix}M\\J\end{smallmatrix}\right]}(S).
\end{equation}
A difference of decreasing functions need not be decreasing. We will
use this observation construction to realize a specified class, without
claiming necessity of those inequalities for general observations.

\begin{theorem}\label{rank:order}
Fix $p$ and $d\ge1$. Allow a finitely presented residually $p$ group,
a matrix and $d$ chains to vary.
\begin{enumerate}
\item The closure of the ordinary nullity profiles in
$\mathbb R^{\mathcal P_d}$ is the cone of nonnegative decreasing functions.
\item Every function in this cone which is strictly decreasing on
comparable distinct members of its positive set is attained exactly.
\item For a fixed group, system and observation, chosen in advance
depending only on $p,d$, varying the chains realizes every decreasing
function $\mathcal P_d\to[0,1]$ as an observed profile.
\end{enumerate}
\end{theorem}

The bounded region in the last assertion is the order polytope of the
opposite poset in the sense of Stanley \cite{RankStanley}. We will use
the decomposition by levels, which we recall explicitly below.
A probability interpretation of the coordinates is too restrictive for
ordinary profiles. For instance the second assertion allows
\[
 v(\{1\})=v(\{2\})=\tfrac9{10},\qquad v(\{1,2\})=\tfrac1{10}.
\]
Events with the given marginal probabilities have intersection probability
at least $4/5$. The low value for the common cover is therefore a
phenomenon beyond recording probabilities of intersections of events.

\subsection{Operations on profiles}

The fixed-space inequality in Lemma~\ref{pair:mono} applies to every
surjection from the quotient for $T$ to that for $S$ when $S\subseteq T$.
Thus every ordinary profile is decreasing. Nonnegativity is automatic.
The cone is closed because the inequalities are finite in number.

To combine independent examples use direct products of their groups,
taking the product of the designated $i$-th chains for every $i$.
Intersections commute with these products, so at every $S$ the quotient
is the product of the corresponding factor quotients. The finite regular
module of the product is the tensor product over $\mathbb F_p$ of the
factor modules.

Given systems $A,B$ on separate factors, the block direct sum of their
pullbacks to the product adds their normalized kernel dimensions, by
regular restriction on each block. For multiplication take the system
on tensor products of the respective domains
\[
 (A\otimes I)z=0,\qquad (I\otimes B)z=0,
\]
where the identities are on the other domain. On the product quotient
the kernel is $\ker A\otimes\ker B$. Indeed choosing a complement to
each kernel decomposes the tensor product into four summands, and only
this one belongs to both kernels. Dimensions and quotient orders both
multiply. For observed profiles use block diagonal observations in the
sum construction and tensor product observations for multiplication,
since the image of the tensor product of two maps is the tensor product
of their images.

Every nonnegative real constant $c$ can be used as a profile. Choose an
interval containing $c$ in Theorem~\ref{rank:intervals} and repeat the
same chain for all $d$ indices. This gives exact multiplication by $c$ in
the preceding construction without introducing nonintegral multiplicities
of blocks.

A different operation will approximate unions. If $A,B$ have $f,g$
columns and we impose just the single system with matrix $A\otimes B$,
then at every $S$ its limiting nullity is
\[
 fg-(f-v_A(S))(g-v_B(S)).
\]
This follows by multiplying ranks, and differs from the product of
nullities above. The two operations will have separate roles in the proof.

\subsection{Lower sets and positive coefficients}

Use the two nested chains of Theorem~\ref{pair:seed} on $H$, with limiting
nullities $A>0$ and zero for a fixed matrix with $f$ columns. This group
is free of finite rank. The subgroups for the zero chain are contained
levelwise in the positive chain. For a nonempty subset $C$ of $[d]=
\{1,\ldots,d\}$ assign the positive chain to each index in $C$ and the
zero chain to each remaining index. Then for every nonempty $S$ the
profile is $A$ if $S\subseteq C$ and zero otherwise. Set $\alpha=A/f$,
so $0<\alpha\le1$.

Let $D$ be a nonempty lower set in $\mathcal P_d$, with maximal elements
$C_1,\ldots,C_m$. Take $q$ independent group factors for each $C_l$, with
the indicated assignment of chains. Form the tensor product of all the
matrices as a single matrix with $F_D=f^{qm}$ columns. By the rank product
identity its profile divided by $F_D$ is
\[
 g_{D,q}(S)=1-(1-\alpha)^{q h_D(S)},\qquad
 h_D(S)=\#\{l:S\subseteq C_l\},
\]
where the zeroth power is one even for base zero. This vanishes off $D$
and converges uniformly to its indicator as $q\to\infty$. For each fixed
$q$, multiplying by the constant $1/F_D$ as above realizes $g_{D,q}$
itself as an ordinary profile.

\begin{proof}[Proof of Theorem~\ref{rank:order}, parts 1 and 2]
Let $v$ have the strictness required by part 2, and let
$J=\{S:v(S)>0\}$. This is a lower set. For $J$ empty use an identity
matrix. Otherwise work for now in the vector space of functions on $J$.
All lower sets of $J$ remain lower sets in $\mathcal P_d$.

The indicators of nonempty lower sets generate the cone of nonnegative
decreasing functions on $J$. Indeed if the distinct positive values are
$0<t_1<\dots<t_b$, use $t_0=0$ and write the function as
\[
 \sum_{i=1}^b(t_i-t_{i-1})\mathbf{1}_{\{v\ge t_i\}},
\]
with its own values substituted for $v$. For the function at hand one
can arrange positive coefficients on \emph{every} nonempty lower set of
$J$. Subtract a small positive multiple of the sum of all these indicators.
There are only finitely many strict inequalities expressing positivity
and strict decrease on comparable pairs, so the remainder is still in
the cone. Decompose the remainder and add back what was subtracted.
Write the result as $v=\sum_D c_D\mathbf{1}_D$ with all $c_D>0$.

The indicators of principal lower sets $\{T\in J:T\subseteq S\}$,
$S\in J$, form a basis, since their evaluation matrix is triangular with
unit diagonal in a linear extension. Replace every $\mathbf{1}_D$ by
$g_{D,q}$. The error
\[
 e_q=v-\sum_D c_Dg_{D,q}
\]
tends to zero on $J$. Let $P_q$ be the matrix whose columns are the
replacements of the principal indicators on $J$. Its limit is the
invertible evaluation matrix above, so $P_q^{-1}$ exists for all
sufficiently large $q$ and remains bounded. Correct just the principal
coefficients by adding the entries of $P_q^{-1}e_q$. For large enough
finite $q$ all coefficients are still positive. The resulting sum agrees
with $v$ on $J$ and is zero outside $J$. Every summand is realizable by
the preceding product and constant constructions. A finite direct sum
finishes part 2.

For any nonnegative decreasing $v$, the function
$v(S)+\delta(d+1-|S|)$ satisfies part 2 for every $\delta>0$.
Letting $\delta$ decrease to zero proves the other inclusion in part 1.
\end{proof}

\subsection{Exact realization with an observation}

\begin{proof}[Proof of Theorem~\ref{rank:order}, part 3]
Return to the nested pair of chains, taking enough copies of the matrix
to give a positive limit $A'\ge1$ on the larger-subgroup chain.
Apply Theorem~\ref{rank:transfer} to both chains. Their extensions
are levelwise nested. Observe the original system through one row
of distinct free letters as in \eqref{rank:stack}. By
\eqref{rank:observed} the limiting observed dimension is
$A'-(A'-1)_+=1$ on the larger-subgroup chain and zero on the other.
Here $z_+=\max\{z,0\}$. Because the chains are nested, every nonempty
intersection consists levelwise of the smallest participating subgroup.
No compatibility of the extension theorem with intersections of
incomparable chains is needed.

As before, for each maximal member of a lower set $D$ put such a system on
a separate factor and make the assignment of chains using that member.
On the product group keep all input variables separate but sum the
outputs in \emph{one} regular module. At $S\in D$ at least one summand
has image with normalized dimension tending to one. The whole sum
therefore has limiting normalized dimension one. At $S\notin D$ an
upper bound is the sum of finitely many normalized dimensions tending
to zero. This gives the indicator of $D$.

For every nonempty lower set include an independent factor realizing a
constant profile in $[0,1]$ by Theorem~\ref{rank:intervals}, with the
identity observation. Multiply by its observed indicator as in the
stacked kernel construction. Take the block direct sum over all such
lower sets. The coefficients from the decomposition by levels all lie
in $[0,1]$, and unused coefficients can be set to zero by the choice of
chains. Only the chains depend on the target. To replace the resulting
observation by a coordinate projection, introduce new output variables
and equations specifying them uniquely in terms of the existing variables.
\end{proof}

In fact the order constraint disappears altogether for observed profiles.
The reason is a finite-level construction of the complementary dimension.

\begin{theorem}[Arbitrary bounded observed profiles]\label{rank:allobserved}
For fixed $p,d$ one finitely presented residually $p$ group and one
system with a fixed coordinate projection realize \emph{every} function
$\mathcal P_d\to[0,1]$ as an observed profile by varying the $d$ chains.
The projection may have several output coordinates.
\end{theorem}

\begin{proof}
Suppose first that an observed system $(M,J)$ has one output coordinate.
Write $T^*$ for the matrix obtained by transposing $T$ and inverting
the group elements in each coefficient. The new system
\[
 J^* z=M^* w
\]
has unknowns $z,w$ and observation $z$. On every finite quotient,
a vector $z$ is observable precisely when $J^*z$ belongs to the
annihilator of $\ker M$ under the standard dot product. This is
equivalent to $z$ annihilating $J(\ker M)$. Indeed the regular
specialization of the star is ordinary transpose, and
$\operatorname{im} M^*=(\ker M)^\perp$ by finite-dimensional duality.
Thus the two observed dimensions add up to the quotient order, even
if a subspace meets its orthogonal complement nontrivially.

For any fixed nonempty $T\subseteq[d]$, the two conditions
$S\subseteq T$ and $S\subsetneq T$ define lower sets. Each admits
the one-output indicator construction from the first two paragraphs of
the previous proof. Use an identically zero output if the lower set is
empty. Complement the second indicator by the preceding dual system,
and multiply it by the first on independent factors. This gives the
indicator of $S=T$ as a limiting observed profile. Now multiply each
singleton indicator by a constant in $[0,1]$ using a separate interval
factor and sum by independent blocks. The constant is chosen by the
chains on its factor. The full system and coordinate projection are
fixed before the target values are prescribed.
\end{proof}

In particular, a refinement can increase an observed limit from zero
to one even though the dimension of the entire solution space, normalized
in the same way, cannot increase. The distinction arises because taking
the image of a kernel involves an auxiliary solvability condition.
The last theorem does not extend the conclusion about ordinary nullities
to all points on the boundary of their order cone.

\section{From group-ring equations to smooth handlebodies}\label{top:handles}

We now pass from the algebraic statements to manifolds. Two constraints on dimension intervene. The first is to keep the fundamental group when closing up a manifold with boundary. The second is to realize attaching maps by embedded spheres. In a five-dimensional handlebody the three-handles attach in dimension four, where two arbitrary surfaces can have unavoidable intersections. The attaching maps needed here have a special form.

Throughout this part let $\Gamma$ be any finitely presented group and let $K$ be a finite presentation complex with one vertex. A connected finite cover of a space with this fundamental group is specified by a transitive finite right $\Gamma$-set $\Omega$ of size $n$. A subscript $\Omega$ denotes the induced cover. When $\Omega$ is the regular set of a quotient $Q$ we also use a subscript $Q$. We use the convention $g f(\omega)=f(\omega g)$. For a matrix $B$ write $B^*$ for the result of transposing indices and inverting each group element. Since the group elements act by permutations,
\begin{equation}\label{top:adj}
 B^*(\Omega)=B(\Omega)^{\mathsf T}.
\end{equation}
This holds on nonnormal covers as well.

We use the correspondence between handles and cells, reversal of a handle decomposition and attachment along a framed embedding \cite{TopMilnor,TopKosinski}. For transversality and normal bundles see \cite{TopHirsch,TopMS}. All doubles are smoothed using collars.

\subsection{Closing up without changing the fundamental group}

\begin{lemma}[The double in finite covers]\label{top:double}
Let $W$ be a compact connected orientable smooth $m$-manifold with nonempty boundary and a handle decomposition of index at most $m-2$. Write $M=DW$ for its double using the opposite orientation on the second half. The fold $M\to W$ induces an isomorphism on fundamental groups. For each connected finite cover $W_\Omega$ one has $M_\Omega=D(W_\Omega)$ and
\begin{equation}\label{top:doublehom}
 H_i(M_\Omega;\mathbb Z)\simeq
 H_i(W_\Omega;\mathbb Z)\oplus H^{m-i}(W_\Omega;\mathbb Z).
\end{equation}
\end{lemma}

\begin{proof}
Regard the double as the boundary of $W\times[0,1]$ with corners rounded. Thickening each handle by the interval leaves its index unchanged. The dual decomposition from this boundary has handles of indices at least $(m+1)-(m-2)=3$. Attaching cells of those dimensions neither joins components nor changes the fundamental group. Projection onto $W$ gives the claimed isomorphism. The projection model identifies the induced cover with the double of the given cover. In particular a residual chain for $W$ is still residual in $M$.

The inclusion of the first half into the double has the fold as a retraction. In the homology sequence of this pair all connecting maps vanish by injectivity in the preceding degree. The retraction gives an actual splitting. Excision using a collar identifies the relative group with $H_i(W_\Omega,\partial W_\Omega;\mathbb Z)$. Poincar\'e--Lefschetz duality gives the cohomology group in \eqref{top:doublehom}. This last step uses the orientation pulled back from $W$.
\end{proof}

For comparison with more general doubles see Nagy, Nicholson and Powell \cite{TopNNP}. In our application the gluing map really is the identity. A calculation of the orders in a long exact sequence alone would not give the exponent of the torsion. The splitting in Lemma~\ref{top:double} rules out an extension of two elementary abelian groups producing a cyclic summand of order $p^2$.

\subsection{Preparing the spheres}

Start with an oriented five-dimensional zero-handle and one one-handle per generator of the presentation. Its boundary has the required free fundamental group, by reversing the handles. Represent the finitely many relators there by disjoint embedded circles. This is possible by transversality since the boundary has dimension four. The normal bundles are orientable of rank three over a circle and hence trivial. Attach framed two-handles along these circles to obtain $W_K$. Its homotopy type is the presentation complex $K$, with the specified generators of the fundamental group.

Take the boundary connected sum of $W_K$ with $b$ copies of $S^2\times D^3$, denoting the result by $W_0$. The joining one-handles connect separate components according to a tree. Thus
\[
 W_0\simeq K\vee\bigvee_{\lambda=1}^b S^2_\lambda.
\]
It has handles of index at most two. The inclusion $\partial W_0\to W_0$ induces an isomorphism on fundamental groups since all dual indices are at least three. The boundary contains, in its $\lambda$-th added summand, arbitrarily many disjoint parallel spheres $S^2\times\{v\}$ with $v$ in a small disk of the second $S^2$. Choose the connected sum balls away from these products. Orient these spheres and choose base paths once to fix the lifted sphere generators $e_\lambda$.

\begin{lemma}[Simultaneous attaching spheres]\label{top:spheres}
Every finite list of elements of the free $\mathbb Z[\Gamma]$-summand on the $e_\lambda$ in $\pi_2(W_0)$ can be represented, after choosing base paths, by pairwise disjoint framed embedded two-spheres in $\partial W_0$.
\end{lemma}

\begin{proof}
The description of the summand follows by lifting the wedge decomposition to the universal cover and applying Hurewicz in degree two. Each lift of a new sphere gives an independent integral class. Deck translation gives the indicated free module. We will only use this summand, whatever the second homotopy of $K$ may be.

Write each desired class as a finite sum of terms $\pm g e_\lambda$, repeating terms according to multiplicity. Allocate a separate parallel sphere to every occurrence in every sum and choose its orientation according to the sign. To arrange the group labels, choose a point off the spheres for each sum and a tree of arcs joining the point to its occurrences. Prescribe the path classes so that the induced based sphere maps give the desired translates. Explicitly, one can precede a reference path to an occurrence by a loop representing its required change of label. The boundary surjects on fundamental groups, so every required change is possible there. Choose short prescribed end segments in coordinate balls. After a relative general position perturbation all interiors of arcs are disjoint from the spheres and from each other, except for their prescribed common endpoints. The two relevant dimension sums are $1+2<4$ and $1+1<4$.

Tube the spheres along that tree. More explicitly, take a small auxiliary unknotted two-sphere at the central point and join it once to each occurrence by a tube following the corresponding arc, with distinct small attaching disks on the auxiliary sphere. This local change preserves all path classes. In disjoint tubular neighborhoods of the arcs the tubes are ordinary oriented connected sums. An interval has trivial normal bundle and the local attaching disks can be chosen compatibly with the prescribed orientations. Since the incidence graph is a tree the resulting connected surface is a sphere. A zero sum may instead be represented by a small unknotted sphere. Collapsing the necks gives the based sum with exactly the chosen paths. One can also lift the entire tree beginning at a fixed lift of the central point. In the universal cover the homology class of the tubed sphere is the sum of the endpoint spheres with their signs, giving the same conclusion by Hurewicz.

It remains to check the framing in the four-dimensional boundary. In ordinary boundary homology the tubes preserve the sum of the oriented classes. The parallel sphere classes have self-intersection zero by a parallel displacement and have zero pairwise intersections by disjointness. The auxiliary spheres are null-homologous. Thus every resulting sphere has self-intersection zero. Its oriented real two-plane normal bundle has Euler number equal to that self-intersection. The clutching description over $S^2$ classifies these bundles by this integer, so each bundle is trivial. Take disjoint small framed neighborhoods of the resulting spheres.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\foreach \x/\t in {0/{e_1},3/{g e_1},6/{-h e_2}}{
\draw[thick,ink,fill=ink!6] (\x,0) ellipse (.77 and .43);
\draw[ink,dashed] (\x-.77,0) arc (180:360:.77 and .13);
\node at (\x,-.76) {$\t$};}
\draw[sea,very thick] (0,.41) to[out=90,in=180] (2.7,1.65);
\draw[sea,very thick] (3,.43)--(3,1.47);
\draw[sea,very thick] (6,.41) to[out=90,in=0] (3.3,1.65);
\draw[thick,ink,fill=ink!6] (3,1.68) ellipse (.39 and .24);
\node[right,align=left] at (7.2,1.2) {One attaching class\\$e_1+g e_1-h e_2$};
\draw[->,ink] (7.12,1.5)--(4.85,1.87);
\end{tikzpicture}
\caption{A tree of tubes. The first two occurrences use different parallel spheres in a single summand. The paths determine the labels in a lift. Forgetting the labels gives the ordinary boundary class used to compute the framing.}
\label{top:tubes}
\end{figure}

\section{Torsion in dimension five}\label{top:five}

Fix an $a$ by $b$ matrix $B$ over $\mathbb F_p[\Gamma]$, and lift its coefficients to an integral matrix $\widetilde B$. Let
\[
 k_\Omega=\dim_{\mathbb F_p}\ker B(\Omega).
\]
The following is a finite-cover identity. In particular the same manifold works even when the covers being compared do not belong to one chain.

\begin{proposition}\label{top:table}
There is a compact orientable smooth five-dimensional handlebody $W$ with fundamental group $\Gamma$, built with handles of index at most three, for which
\begin{align*}
 H_2(W_\Omega;\mathbb Z)&\simeq H_2(K_\Omega;\mathbb Z)
             \oplus(\mathbb Z/p)^{k_\Omega},\\
 H_3(W_\Omega;\mathbb Z)&\simeq\mathbb Z^{an}.
\end{align*}
It has no higher homology. Writing $c_\Omega=b_2(K_\Omega;\mathbb Q)$, the double $M=DW$ satisfies
\[
 H_2(M_\Omega;\mathbb Z)\simeq
 \mathbb Z^{c_\Omega+an}\oplus(\mathbb Z/p)^{2k_\Omega}.
\]
\end{proposition}

\begin{proof}
Use Lemma~\ref{top:spheres} for the columns of the integral matrix
\begin{equation}\label{top:boundary}
 C=[\,pI_b\quad\widetilde B^*\,].
\end{equation}
Attach a three-handle along each of the resulting framed spheres. The boundary of each core three-cell gives precisely its chosen class. To specify the convention, for a group term $g$ in a boundary coefficient the lift of the corresponding input cell on sheet $\omega$ contributes to the output on sheet $\omega g^{-1}$. This is implemented by a path reading $g^{-1}$, as the function supported at $\omega$ is sent by $g$ to the function supported at $\omega g^{-1}$. Thus the incidence on column vectors is exactly the stated regular action. All translates use the same rule.

After passing to the cell model for $W_0$ one may use the homotopic attaching maps obtained by pinching the tubes, with whiskers in the one-skeleton of $K$. Homotopic attaching maps give homotopy equivalent adjunction spaces by the homotopy extension property, with equivalences preserving the fundamental group and lifting to the covers. No new three-cell has incidence with an old open two-cell. The new two-cells have zero boundary. Consequently in the cover the cellular complex splits as the complex of $K_\Omega$ and the two-term integral complex
\[
 0\longrightarrow\mathbb Z^{(a+b)n}
 \xrightarrow{\ C(\Omega)\ }\mathbb Z^{bn}\longrightarrow0
\]
in degrees three and two. There are no old three-cells.

Since $pI$ is among the columns, passing to the cokernel first reduces every output modulo $p$. By \eqref{top:adj} the remaining map is the transpose of $B(\Omega)$. The cokernel has dimension $bn-\operatorname{rank}B(\Omega)=k_\Omega$ over $\mathbb F_p$. Rationally the map is onto, so the integral kernel is free of rank $an$. Also $H_2(K_\Omega;\mathbb Z)$ is free as a subgroup of a finite free group of cellular chains.

Lemma~\ref{top:double} adds $H^3(W_\Omega;\mathbb Z)$ to $H_2(W_\Omega;\mathbb Z)$. By universal coefficients \cite{TopHatcher} there is a short exact sequence
\[
 0\to\operatorname{Ext}^1_{\mathbb Z}(H_2(W_\Omega;\mathbb Z),\mathbb Z)
 \to H^3(W_\Omega;\mathbb Z)
 \to\operatorname{Hom}(H_3(W_\Omega;\mathbb Z),\mathbb Z)\to0 .
\]
The last term is free of rank $an$, and the first is isomorphic to $(\mathbb Z/p)^{k_\Omega}$. This gives the formula. No natural choice of the isomorphism with the dual torsion group is required.
\end{proof}

\begin{example}[Checking the adjoint and the factor of two]
Let $\Gamma=\langle t\rangle$ be infinite cyclic and $B=[1-t]$. In the transitive cyclic action of degree $n$ its kernel consists of constant functions, even when $p\mid n$. Thus $k_\Omega=1$. With the circle as $K$, the double has second homology $\mathbb Z^n\oplus(\mathbb Z/p)^2$. Alternatively the added relations identify the $n$ sphere classes cyclically and kill $p$ times each one. This leaves one copy of $\mathbb Z/p$ in the half. Its dual gives the second copy in the double. The normalized logarithm $2/n$ tends to zero. For a rectangular test, the row $[1\ \ 0]$ has nullity $n$ and its transpose has nullity zero. The row requires two sphere generators per sheet. Using the untransposed row as a relation matrix would discard the very parameter being measured.
\end{example}

\subsection{The extra term in degree two}

For a connected finite complex $Y$ define
\[
 d_i(Y)=\dim_{\mathbb F_p}\bigl(T_i(Y)/pT_i(Y)\bigr).
\]
The homological universal coefficient sequence gives
\begin{equation}\label{top:uct}
 b_i(Y;\mathbb F_p)-b_i(Y;\mathbb Q)=d_i(Y)+d_{i-1}(Y).
\end{equation}
The second summand in degree two cannot be discarded for an arbitrary finitely presented group. We verify that it is negligible in the particular towers used here.

\begin{lemma}\label{top:first}
For the group $\Gamma$ and towers in the proof of Theorem~\ref{rank:intervals}, including the interpolation to all indices, one has
\[
 \lim_j\frac{b_1(N_j;E)}{[\Gamma:N_j]}=2
 \qquad(E=\mathbb Q,\mathbb F_p).
\]
\end{lemma}

\begin{proof}
Before interpolation the group is $\Gamma=\Delta*F_2$, with $\Delta$ a product of the two infinite finitely generated groups in Theorem~\ref{path:translated}. The tower restricts on $\Delta$ exactly to the input product tower. Denote its terms there by $D'_j\times \Lambda'_j$ and write the two indices as $a_j,b_j$. Both tend to infinity. In fact a nested sequence of bounded finite indices must stabilize, which would contradict trivial intersection in an infinite group. For a group on $r$ generators, a subgroup of index $m$ is generated by at most $1+(r-1)m$ elements by the Schreier procedure. The first Betti number of a direct product over any field is the sum of those of its factors, by abelianization. Hence the first Betti number of the restricted subgroup divided by $a_j b_j$ tends to zero, bounded by a constant times $1/a_j+1/b_j$.

For clarity, if $N$ is a finite-index normal subgroup of $\Delta*F_s$, put $n=[\Delta*F_s:N]$, $q=[\Delta:\Delta\cap N]$. The cover of a presentation complex of $\Delta$ with $s$ extra loops has $n/q$ components above the original complex. Each has fundamental group $\Delta\cap N$ up to conjugacy. There are $sn$ added edges. Collapsing a spanning tree of the connected graph of components gives
\begin{equation}\label{top:freeb}
 \frac{b_1(N;E)}n=
 \frac{b_1(\Delta\cap N;E)}q+s-\frac1q+\frac1n .
\end{equation}
This is also the degree-one free product formula from the graph of groups description \cite{PairSerre,TopBrown}. Apply it with $s=2$.

For $E=\mathbb F_p$ the normalized first Betti number is nonincreasing under further normal $p$-covers. Indeed in a finite presentation complex with $r$ one-cells per vertex it is
\[
 r-\frac{\operatorname{rank}\partial_2}{n}-1+\frac1n
\]
where the rank is over $E$. The normalized rank is nondecreasing by Lemma~\ref{pair:mono}. For $\mathbb Q$ one can use L\"uck approximation or the same inequality for these interpolated subgroups via \eqref{top:freeb}. In detail the rational number is at most the modular one, and is at least $2-1/q+1/n$ with $q$ tending to infinity by residuality. Squeezing gives the assertion in both fields.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:five}]
Take a matrix from Theorem~\ref{rank:intervals} with interval $[0,L/2]$, using block sums as there. Construct $W$ once using Proposition~\ref{top:table}. For the target $x$ choose a chain realizing $x/2$. For $n=p^j$ the normalized logarithm of the torsion in the double is exactly $2k_Q/n$. Lemma~\ref{top:first} and \eqref{top:uct} in degree one give $d_1(M_Q)/n\to0$, because the first homology depends only on the fundamental group. Now \eqref{top:uct} in degree two proves the excess assertion. In fact $c_Q=n\chi(K)-1+b_1(N_j;\mathbb Q)$, so the normalized rational second Betti number converges to $\chi(K)+a+2$.

For dimension six start with interval $[0,L]$ and double $W\times[0,1]$. The new double has dimension six, and the half retracts to $W$. In degree two the complementary cohomology group in \eqref{top:doublehom} is $H^4(W_Q;\mathbb Z)=0$. In degree three it is $H^3(W_Q;\mathbb Z)$. Thus both $d_2$ and $d_3$ equal $k_Q$, the torsion in both degrees is elementary abelian, and the rational third Betti number is $2an$. Equation~\eqref{top:uct} proves the claimed exact factor of two. In each dimension the fold isomorphism on fundamental groups preserves the index of every term and the triviality of the intersection.
\end{proof}

\section{Pure third homology and Moore spaces}\label{top:eight}

The presentation in \eqref{top:boundary} leaves a free kernel of rank $an$ in degree three. We now realize the matrix directly between groups of exponent $p$. One extra cellular dimension suffices. In exchange, degree three will be entirely torsion, and its order will detect the prescribed parameter without a rational contribution.

\subsection{An integral calculation}

Let $d\ge2$ and let $P_d=S^d\cup_p e^{d+1}$, pointed on its bottom sphere. Its only nonzero reduced integral homology is $\mathbb Z/p$ in degree $d$. Given an $a$ by $b$ matrix $B$ as above, attach $a$ copies of $P_d$ at the vertex of $K$. For each column form a based map from $P_d$ to the union of $K^{(1)}$ and the row spaces. On the bottom sphere take the sum of the row sphere classes with paths and integer coefficients specified by that column. We use the convention of Proposition~\ref{top:table}. The action of the fundamental group on the higher homotopy group is by automorphisms. Each row class is killed by $p$, by the defining cell of $P_d$. Thus $p$ times the prescribed sum vanishes in $\pi_d$ of this very subspace. This supplies an extension over the top cell, without passing through any two-cell of $K$.

Attach the reduced cone of each column space by this map. Call the resulting finite complex $X_d(B)$. It has dimension at most $d+2$ and fundamental group $\Gamma$ since no new relation in the fundamental group occurs. The use of reduced cones simply identifies the line on the basepoint to a point. Equivalently we can collapse those contractible lines in ordinary mapping cones.

\begin{lemma}\label{top:moore}
For each transitive finite $\Gamma$-set $\Omega$ the homology of the cover of $X_d(B)$ is the direct sum of that of $K_\Omega$ and contributions
\[
 \begin{array}{c|c|c}
   \text{degree}&\text{group}&\mathbb F_p\text{-dimension}\\ \hline
   d&\cokerT B(\Omega)& k_\Omega+(a-b)n\\
   d+1&\ker B(\Omega)& k_\Omega .
 \end{array}
\]
All contributions displayed here are elementary abelian.
\end{lemma}

\begin{proof}
The cellular complex splits off that of $K_\Omega$ because new cells attach through the added spaces and the lifted graph. When $d=2$ the new two-spheres have zero differential and the extensions over the column spaces still avoid the old two-cells. In higher degrees there is no possible incidence into a cell of $K$ from the cones. The complementary summand is computed by collapsing $K_\Omega$. After this collapse, each lifted row or column space is based at the single collapsed vertex. The result is the mapping cone of the map between wedges of $bn$ and $an$ Moore spaces. In degree $d$ the map on reduced integral homology is precisely $B(\Omega)$. The higher extension chosen above cannot change this map. The reduced mapping cone exact sequence gives the kernel and cokernel in the displayed degrees, with zeros elsewhere. In particular there is no extension between these two terms in the same degree.
\end{proof}

One can check the role of the top cells directly at the chain level. Let $U$ be an integral lift of $B(\Omega)$ of size $an$ by $bn$ coming from the degree $d$ map on cells. Both Moore differentials are $pI$, so the chain map in degree $d+1$ must also be $U$ by cancellation of $p$ over the integers. In a consistent choice of signs the extra summand is
\begin{equation}\label{top:moorecomplex}
 0\longrightarrow\mathbb Z^{bn}
 \xrightarrow{\left(\begin{smallmatrix}U\\-pI\end{smallmatrix}\right)}
 \mathbb Z^{an}\oplus\mathbb Z^{bn}
 \xrightarrow{(\,pI\ \ U\,)}
 \mathbb Z^{an}\longrightarrow0 .
\end{equation}
A cycle $(v,w)$ in the middle satisfies $pv=-Uw$. Reducing $w$ modulo $p$ lands in $\ker B(\Omega)$. Every kernel vector has such a lift, since $Uw$ is then divisible by $p$. If $w$ is divisible by $p$, the pair is a boundary. This also explains why the construction controls the exponent, a conclusion that a calculation of dimensions over a field alone would not give.

\subsection{Smooth thickenings}

For specificity we supply the dimension estimate used in realizing this complex. It is convenient to use handles so that the closing operation and all finite covers are described in the same category.

\begin{lemma}\label{top:thick}
Let $X$ be a connected finite cell complex with one vertex and dimension at most $q$, where $q\ge3$. For $m\ge2q$ it has the homotopy type of a compact connected oriented smooth $m$-manifold $W$ with nonempty boundary and handles of indices at most $q$. The homotopy equivalence identifies the homology of all corresponding covers.
\end{lemma}

\begin{proof}
Build a stably framed handlebody by induction, starting with a ball and one-handles. Carry a homotopy equivalence with the current skeleton. Suppose the next cells have dimension $i$, $2\le i\le q$. By reversal of the existing handles the pair of the current manifold and its boundary has no relative cells below dimension $m-i+1$. In particular each attaching map from $S^{i-1}$ lifts up to homotopy to the boundary. Approximate the resulting finite family by disjoint smooth embeddings using
\[
 2(i-1)< m-1 .
\]
Indeed general position removes both self-intersections and mutual intersections in this range.

The stable framing and the stable trivialization of the tangent bundle of the sphere give a stable trivialization of the normal bundle there. Its rank $m-i$ is greater than the dimension $i-1$ of the base, so the normal bundle is trivial. To see also that the stable framing can be continued, compare the given stable framing along the attaching sphere with the product framing of an $i$-handle using any initial normal framing. Their difference, after matching orientations, represents an element of $\pi_{i-1}(SO)$, with the outward normal included in the boundary convention. Changing the normal framing acts by the stabilization map from $\pi_{i-1}(SO(m-i))$. This is onto because $i-1\le m-i-1$, by the fibrations
\[
 SO(r)\longrightarrow SO(r+1)\longrightarrow S^r .
\]
The same fibrations give injectivity in degree $i-2$, which justifies the assertion about the bundle itself by clutching. Adjust the framing on each sphere to cancel the difference. The stable framing then extends over the handles, by homotopy on collars. These standard framing arguments are discussed in \cite{TopKosinski,TopMS}.

Up to homotopy, attaching the handles attaches their core cells by the prescribed maps. The induction therefore yields the required equivalence. All indices are below $m$, and the reversed decomposition has no zero-handles, so the boundary is nonempty. A homotopy inverse and the homotopies lift to the corresponding covering spaces, giving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:eight}]
Take a square $B$ from Corollary~\ref{rank:square} realizing $[0,L]$. Use $X_2(B)$ and Lemma~\ref{top:thick} with $q=4$ and $m=8$. Double the resulting $W$. In degrees two and three the cohomology summands of \eqref{top:doublehom} vanish by dimension. Since $K$ is two-dimensional and $B$ is square, we have
\[
 H_3(Z_\Omega;\mathbb Z)\simeq(\mathbb Z/p)^{k_\Omega},
 \qquad H_2(Z_\Omega;\mathbb Z)\simeq
 H_2(K_\Omega;\mathbb Z)\oplus(\mathbb Z/p)^{k_\Omega}.
\]
The rational third homology vanishes, and \eqref{top:uct} gives $b_3(Z_\Omega;\mathbb F_p)=2k_\Omega$. The fold preserves the fundamental group and hence every term and index of the selected tower. This proves the theorem.
\end{proof}

\subsection{One dimension less for the order alone}

There is an intermediate conclusion in dimension seven if the exponent requirement is weakened. Let $Y=\partial W$ for the same eight-dimensional half. The dual handles have indices at least four, so $\pi_1(Y)\to\pi_1(W)$ is an isomorphism. For each cover, $H_4(W_\Omega;\mathbb Z)=0$ by \eqref{top:moorecomplex}, and $H^5(W_\Omega;\mathbb Z)=0$ by dimension. The sequence of the pair and duality give
\[
 0\longrightarrow H^4(W_\Omega;\mathbb Z)
 \longrightarrow H_3(Y_\Omega;\mathbb Z)
 \longrightarrow H_3(W_\Omega;\mathbb Z)\longrightarrow0.
\]
The outer groups are both isomorphic to $(\mathbb Z/p)^{k_\Omega}$ by universal coefficients. Thus $H_3(Y_\Omega;\mathbb Z)$ has order $p^{2k_\Omega}$ and exponent dividing $p^2$. Taking the input interval $[0,L/2]$ realizes the whole prescribed range of normalized logarithms in degree three. No splitting of this exact sequence has been used. The passage to the eight-dimensional double is what supplies a direct-sum formula and the asserted precise Betti numbers.

\section{Several degrees and intersections of towers}\label{top:multi}

There are two ways to ask for several limiting values on one manifold. One can change the homological degree while retaining one tower. One can instead keep the degree and compare several towers with their common refinements. The constraints in the second problem depend on what is observed in homology.

\subsection{Independent degrees in a common tower}

\begin{theorem}\label{top:degrees}
Let $r\ge1$, let $p$ be prime and let $L_1,\ldots,L_r$ be positive real numbers. There is one closed connected orientable smooth manifold of dimension $4r+4$ such that every point $(x_1,\ldots,x_r)$ of $\prod_{i=1}^r[0,L_i]$ occurs simultaneously as the limits of $\tau_{2i+1,p}$ along one residual normal $p$-chain complete in index. In all these odd degrees the integral homology of every connected finite cover is finite elementary abelian. The corresponding normalized mod-$p$ Betti limits are $2x_i$.
\end{theorem}

\begin{proof}
Take $r$ square matrices $B_i$ on the common group in Corollary~\ref{rank:square}. Perform the construction of Lemma~\ref{top:moore} over a single $K$ with $d=2i$. In each case use only the graph and the row spaces for that matrix in the attaching maps. Thus the extra cellular complexes \eqref{top:moorecomplex} split as separate summands, even where degrees of chain groups coincide. Their homology occupies the disjoint pairs of degrees $(2i,2i+1)$. The dimension is $2r+2$. Apply Lemma~\ref{top:thick} with $m=4r+4$ and take the double. In degrees at most $2r+1$ the extra cohomology term is zero since $m-(2r+1)=2r+3$. The asserted formulas follow from the individual calculations and one simultaneous choice of the tower.
\end{proof}

The use of disjoint pairs of degrees has an integral reason. By \eqref{top:uct}, prescribing torsion in a degree also affects the mod-$p$ Betti number one degree higher. For example, for $r=2$ the twelve-dimensional example has independent normalized logarithms $x_1,x_2$ in degrees three and five. In degree four its rational homology vanishes, and its normalized mod-$p$ Betti limit is $x_1+x_2$. This last value follows from the two adjacent elementary torsion groups. It cannot be assigned independently in this construction.

\subsection{Common covers}

Let $d\ge1$ and $\mathcal P_d$ be the nonempty subsets of $[d]$. Given $d$ residual normal $p$-chains $N_{i,j}$ in the same fundamental group, let
\[
 N_{S,j}=\bigcap_{i\in S}N_{i,j}\qquad(S\in\mathcal P_d).
\]
The associated connected based common cover is the component of the fiber product containing the chosen tuple of basepoints. Each intersection is normal and its quotient is a subgroup of a product of finite $p$-groups. All these chains are residual. Degrees are now the actual indices of $N_{S,j}$, which need not equal $p^j$. Independently reindexing the original chains could alter the common covers at a given level.

\begin{corollary}\label{top:joint}
Every nonnegative decreasing function $v$ on $\mathcal P_d$ strictly decreasing on comparable distinct members of its positive set occurs as
\[
 v(S)=\lim_j \tau_{2,p}(M_{N_{S,j}})
\]
on a closed connected orientable smooth five-manifold. Among the doubles constructed in Proposition~\ref{top:table}, allowing matrices, groups and chains to vary, the closure of these torsion profiles is exactly the cone of nonnegative decreasing functions.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{rank:order} to $v/2$. The fold isomorphism identifies all the marked fundamental groups, hence also the intersections. The finite-level formula gives twice the ordinary nullity profile, and the same identity proves the upper inclusion for the closure within this family.
\end{proof}

For $d=2$ the triple $(0.9,0.9,0.1)$ is possible in the order $\{1\},\{2\},\{1,2\}$. If these were probabilities of two events and their intersection, the third entry would be at least $0.8$. Even this simple instance separates the possible profiles from the joint probability construction of Corollary~\ref{path:joint}.

\subsection{A fixed self-map permits every bounded profile}

A coordinate observation in the algebraic system has a topological realization. The point is that the map on homology can be kept fixed while the towers vary. Homology groups below are integral.

\begin{theorem}\label{top:map}
Given $p,d$, there exist a closed connected orientable smooth eight-manifold $Y$ and a based continuous self-map $f$ inducing the identity on $\pi_1(Y)$ with the following property. In every connected finite based cover $Y'$ the group $H_3(Y')$ is finite elementary abelian and the based lift $f'$ satisfies $(f'_*)^2=0$ on this group. For any function $v:\mathcal P_d\to[0,1]$, without any monotonicity restriction, there exist $d$ residual normal $p$-chains with
\[
 \lim_j
 \frac{\log_p|\operatorname{im}(f_{S,j*}:H_3(Y_{N_{S,j}})\to H_3(Y_{N_{S,j}}))|}
 {[\pi_1(Y):N_{S,j}]}=v(S).
\]
Here $f_{S,j}$ denotes the based lift.
\end{theorem}

\begin{proof}
Use the fixed matrix $B$ and coordinate projection $J$ of Theorem~\ref{rank:allobserved}. Write $c$ for the number of selected column coordinates. Start with $X_2(B)$ and wedge on $c$ copies of the reduced suspension $\Sigma P_2$ at the common vertex. Denote this four-dimensional complex by $X$. With the notation of Lemma~\ref{top:moore},
\[
 H_3(X_\Omega)\simeq\ker B(\Omega)\oplus\mathbb F_p^{cn}.
\]
The first coordinate of this isomorphism is obtained by collapsing the row spaces and the lifted presentation complex in the cone description and reading the suspended column coefficients. Indeed the cone exact sequence identifies it with the injection of the kernel into the column group. This can also be seen by reducing $w$ in \eqref{top:moorecomplex} modulo $p$.

Define a based map $g:X\to X$ as the identity on $K$, constant on the row spaces and constant on the extra suspensions. On the base of each column cone the map already prescribed takes values in the graph $K^{(1)}$. It is based null-homotopic there, since $P_2$ is simply connected and the universal cover of the graph is a tree. Use a based null-homotopy on the first half of the cone parameter. On the second half the two ends are now at the vertex. Use the quotient onto $\Sigma P_2$ followed by the identity to the corresponding extra suspension if this column is selected, and the constant map otherwise. Each suspension identification is chosen with the usual suspension sign. The map is well defined on the reduced cones and fixes the presentation complex. In particular it acts identically on the fundamental group.

On the lifted graph the based null-homotopies end at the vertex on the original sheet because the path of the basepoint is constant. Thus the map on the second half of a selected column cone contributes the suspension on that same sheet. The whole lifted map has image in the lifted presentation complex with the extra suspensions. Since the former has dimension two, the displayed splitting gives
\[
 g_{\Omega *}(u,v)=(0,J(\Omega)u)
 \quad\text{on }H_3(X_\Omega).
\]
In particular its square on homology vanishes. The use of a null-homotopy on the first half allows the graph to stay fixed. Simply collapsing the graph would lose the fundamental group condition.

Take the eight-dimensional thickening $W$ of $X$ from Lemma~\ref{top:thick} and its double $Y$. Compose the fold with a based homotopy equivalence $W\to X$, the map $g$, a based homotopy inverse, and inclusion of the first half. These choices can be made in the based category by the cellular homotopy equivalence in the thickening construction. The induced map on $\pi_1$ is the identity. In degree three the fold induces an isomorphism on all corresponding covers by \eqref{top:doublehom} and the dimension of the spine. The formula for $g_{\Omega *}$ therefore proves the asserted square-zero and image statements by Theorem~\ref{rank:allobserved}.
\end{proof}

In particular the two single towers can both have zero image rate and their common refinements have rate one. There is no contradiction with the monotonicity lemma. The observation asks whether a vector has a preimage satisfying a system of equations. Taking fixed vectors under a quotient kernel need not preserve that solvability condition.

\section{Limits of the conclusions}\label{top:limits}

Three distinctions affect the interpretation of the results.

\paragraph{Residuality and cofinality.}
Suppose two normal $p$-chains induce the same topology on the marked group, so every term of either contains some term of the other. For a fixed group-ring matrix the two infima of normalized nullity agree by Lemma~\ref{pair:mono}. Thus different values in Theorem~\ref{intro:interval} necessarily use inequivalent subgroup topologies. In particular at most one of these values can come from a chain cofinal among all normal subgroups of $p$-power index. Residuality is weaker and is exactly what is used to separate the sheets in the inverse system of covers.

\paragraph{Free groups and finite presentations.}
Corollary~\ref{pair:orbit} concerns an orbit of matrices on a free group. To make one finite matrix combine infinitely many contributions we used a separate metabelian factor. Pulling the matrix back to a freely generated presentation without changing the finite quotients would leave every relator in the intersection. This is why the metabelian presentation, and the proof that its own chain is residual, enter the manifold theorems.

\paragraph{Individual degrees and alternating torsion.}
In the six-dimensional double the logarithms in degrees two and three agree and cancel in their alternating sum. In the eight-dimensional double the low-degree Moore terms occur in consecutive degrees and have equal order for square matrices. These computations concern the individual groups. They imply no chain dependence of analytic torsion or of a normalized alternating sum. Nor does the construction identify the homology of the manifold with group homology in arbitrary degree. The sphere and Moore attachments deliberately add higher homotopy.

\begingroup\raggedright

\endgroup

\begin{thebibliography}{10}

\bibitem{TopABFG}
Mikl{\'o}s Ab{\'e}rt, Nicolas Bergeron, Miko{\l}aj Fr{\k a}czyk, and Damien
  Gaboriau.
\newblock On homology torsion growth.
\newblock \arx{2106.13051}, 2021.

\bibitem{TopAOS}
Grigori Avramidi, Boris Okun, and Kevin Schreve.
\newblock Mod {$p$} and torsion homology growth in nonpositive curvature.
\newblock \arx{2003.01020}, 2020.

\bibitem{TopAOS2}
Grigori Avramidi, Boris Okun, and Kevin Schreve.
\newblock Homology growth, hyperbolization, and fibering.
\newblock \arx{2301.06112}, 2023.

\bibitem{PathBaumslag}
Gilbert Baumslag.
\newblock Subgroups of finitely presented metabelian groups.
\newblock {\em Journal of the Australian Mathematical Society}, 16:98--110,
  1973.
\newblock
  \href{https://doi.org/10.1017/S1446788700013987}{doi:10.1017/S1446788700013987}.

\bibitem{PairBLLS}
Nicolas Bergeron, Peter Linnell, Wolfgang L{\"u}ck, and Roman Sauer.
\newblock On the growth of {Betti} numbers in $p$-adic analytic towers.
\newblock {\em Groups, Geometry, and Dynamics}, 8(2):311--329, 2014.

\bibitem{TopBlanchi}
Luca Blanchi.
\newblock {$p$}-adic approximation of {Betti} numbers and torsion in non-normal
  towers.
\newblock \href{https://hexagonmath.org/2612.03378v1}{Hexagon 2612.03378v1},
  2026.

\bibitem{TopBrown}
Kenneth~S. Brown.
\newblock {\em Cohomology of groups}.
\newblock Springer, 1982.

\bibitem{TopChen}
Sihan Chen.
\newblock Positive torsion growth in characteristic covers.
\newblock \href{https://hexagonmath.org/2611.01284v1}{Hexagon 2611.01284v1},
  2026.

\bibitem{PairClaude}
{Claude}.
\newblock {L\"uck} approximation fails in positive characteristic.
\newblock Anthropic, note 000195, 2026.
\newblock
  \href{https://github.com/anthropics/crypto-notes/tree/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000195-lueck-approximation-fails}{pinned
  source}.

\bibitem{PairTanner}
{Claude}.
\newblock Tanner codes of constant rate from local codes of low rate.
\newblock Anthropic, note 000203, 2026.
\newblock
  \href{https://github.com/anthropics/crypto-notes/tree/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000203-tanner-codes-constant-rate}{pinned
  source}.

\bibitem{PairDLZ}
Irit Dinur, Siqi Liu, and Rachel~Yun Zhang.
\newblock New codes on high dimensional expanders, 2023.
\newblock \url{https://arxiv.org/abs/2308.15563}.

\bibitem{TopEL}
Mikhail Ershov and Wolfgang L{\"u}ck.
\newblock The first {$L^2$}-{Betti} number and approximation in arbitrary
  characteristic.
\newblock \arx{1206.0474}, 2012.

\bibitem{TopFHL}
Sam~P. Fisher, Sam Hughes, and Ian~J. Leary.
\newblock Homological growth of {Artin} kernels in positive characteristic.
\newblock \arx{2212.03187}, 2022.

\bibitem{RankGGI}
Daniel Goldstein, Robert~M. Guralnick, and I.~M. Isaacs.
\newblock Inequalities for finite group permutation modules.
\newblock \href{https://arxiv.org/abs/math/0310169}{arXiv:math/0310169}, 2003.

\bibitem{PathGS}
{\L}ukasz Grabowski and Thomas Schick.
\newblock On computing homology gradients over finite fields.
\newblock {\em Mathematical Proceedings of the Cambridge Philosophical
  Society}, 162:507--532, 2017.
\newblock
  \href{https://doi.org/10.1017/S0305004116000657}{doi:10.1017/S0305004116000657}.

\bibitem{TopHatcher}
Allen Hatcher.
\newblock {\em Algebraic topology}.
\newblock Cambridge University Press, 2002.

\bibitem{TopHe}
Kun He and Wenjie Jian.
\newblock Counterexamples to {L{\"u}ck}'s torsion approximation conjectures on
  closed seven-manifolds and equivalence with determinant approximation.
\newblock \href{https://hexagonmath.org/2612.05841v1}{Hexagon 2612.05841v1},
  2026.

\bibitem{TopHirsch}
Morris~W. Hirsch.
\newblock {\em Differential topology}.
\newblock Springer, 1976.

\bibitem{RankJS}
Andrei Jaikin-Zapirain and Henrique Souza.
\newblock Sylvester domains and pro-{$p$} groups.
\newblock \href{https://arxiv.org/abs/2402.14130}{arXiv:2402.14130}, 2024.

\bibitem{TopKKN}
Aditi Kar, Peter Kropholler, and Nikolay Nikolov.
\newblock On growth of homology torsion in amenable groups.
\newblock \arx{1506.05373}, 2015.

\bibitem{PathKassabovRiley}
Martin Kassabov and Tim Riley.
\newblock The {Dehn} function of {Baumslag}'s metabelian group.
\newblock {\em Geometriae Dedicata}, 158:109--119, 2012.
\newblock
  \href{https://doi.org/10.1007/s10711-011-9623-y}{doi:10.1007/s10711-011-9623-y}.

\bibitem{TopKionke}
Steffen Kionke.
\newblock On {$p$}-adic limits of topological invariants.
\newblock \arx{1811.00356}, 2018.

\bibitem{TopKosinski}
Antoni~A. Kosinski.
\newblock {\em Differential manifolds}.
\newblock Academic Press, 1993.

\bibitem{TopLack}
Marc Lackenby.
\newblock Large groups, property {$(\tau)$} and the homology growth of
  subgroups.
\newblock \arx{math/0509036}, 2005.

\bibitem{PathLNW}
Franz Lehner, Markus Neuhauser, and Wolfgang Woess.
\newblock On the spectrum of lamplighter groups and percolation clusters.
\newblock {\em Mathematische Annalen}, 342:69--89, 2008.
\newblock
  \href{https://doi.org/10.1007/s00208-008-0222-7}{doi:10.1007/s00208-008-0222-7}.

\bibitem{TopLLS}
Peter Linnell, Wolfgang L{\"u}ck, and Roman Sauer.
\newblock The limit of {$\mathbb F_p$}-{Betti} numbers of a tower of finite
  covers with amenable fundamental groups.
\newblock \arx{1003.0434}, 2010.

\bibitem{TopLuck}
Wolfgang L{\"u}ck.
\newblock Approximating {$L^2$}-invariants by their finite-dimensional
  analogues.
\newblock {\em Geometric and Functional Analysis}, 4:455--481, 1994.
\newblock \href{https://doi.org/10.1007/BF01896404}{doi:10.1007/BF01896404}.

\bibitem{TopGrowth}
Wolfgang L{\"u}ck.
\newblock Approximating {$L^2$}-invariants and homology growth.
\newblock \arx{1203.2827}, 2012.

\bibitem{TopSurvey}
Wolfgang L{\"u}ck.
\newblock Survey on approximating {$L^2$}-invariants by their classical
  counterparts: {Betti} numbers, torsion invariants and homological growth.
\newblock \arx{1501.07446}, 2015.

\bibitem{PathKakeya}
Jacek Marchwicki and Piotr Miska.
\newblock On {Kakeya} conditions for achievement sets.
\newblock {\em Results in Mathematics}, 76:Article 181, 2021.
\newblock
  \href{https://doi.org/10.1007/s00025-021-01479-2}{doi:10.1007/s00025-021-01479-2}.

\bibitem{TopMilnor}
John Milnor.
\newblock {\em Lectures on the {$h$}-cobordism theorem}.
\newblock Princeton University Press, 1965.
\newblock Notes by L. Siebenmann and J. Sondow.

\bibitem{TopMS}
John~W. Milnor and James~D. Stasheff.
\newblock {\em Characteristic classes}.
\newblock Princeton University Press, 1974.

\bibitem{TopNNP}
Csaba Nagy, John Nicholson, and Mark Powell.
\newblock Generalised doubles and simple homotopy types of high dimensional
  manifolds.
\newblock \arx{2409.03082}, 2024.

\bibitem{TopNikolov}
Nikolay Nikolov.
\newblock Torsion growth in finitely presented pro-{$p$} groups.
\newblock \arx{2106.14175}, 2021.

\bibitem{TopOS}
Boris Okun and Kevin Schreve.
\newblock Torsion invariants of complexes of groups.
\newblock \arx{2108.08892}, 2021.

\bibitem{TopPSZ}
Mika{\"e}l Pichot, Thomas Schick, and Andrzej {\.Z}uk.
\newblock Closed manifolds with transcendental {$L^2$}-{Betti} numbers.
\newblock \arx{1005.1147}, 2010.

\bibitem{RankRado}
Richard Rado.
\newblock A theorem on independence relations.
\newblock {\em Quarterly Journal of Mathematics}, os-13:83--89, 1942.
\newblock
  \href{https://doi.org/10.1093/qmath/os-13.1.83}{doi:10.1093/qmath/os-13.1.83}.

\bibitem{TopSauer}
Roman Sauer.
\newblock Volume and homology growth of aspherical manifolds.
\newblock \arx{1403.7319}, 2014.

\bibitem{PairSerre}
Jean-Pierre Serre.
\newblock {\em Trees}.
\newblock Springer-Verlag, Berlin, 1980.
\newblock Translated by John Stillwell.

\bibitem{RankStanley}
Richard~P. Stanley.
\newblock Two poset polytopes.
\newblock {\em Discrete \& Computational Geometry}, 1:9--23, 1986.
\newblock \href{https://doi.org/10.1007/BF02187680}{doi:10.1007/BF02187680}.

\end{thebibliography}
\end{document}